\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.05in,bottom=1in,headheight=14pt,headsep=16pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,microtype}
\usepackage{xcolor,tikz}
\definecolor{ink}{RGB}{13,73,91}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={The Separation Dimension of Bethe Minima and the Cost of Clamping},
  pdfauthor={Yusuke Watanabe}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem*{limitthm}{Theorem (Unrestricted interactions)}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}

\newcommand{\B}{\mathcal B}

\newcommand{\cL}{\mathcal L}

\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\ret}{\operatorname{ret}}
\newcommand{\self}{k_{\rm self}}
\newcommand{\kw}{\kappa_w}
\newcommand{\ks}{\kappa_w^{<}}
\newcommand{\fb}{\tau_{\mathrm{FVS}}}
\newcommand{\sep}{d_{\mathrm{sep}}}
\newcommand{\corr}{d_{\mathrm{add}}}
\newcommand{\mh}{\widehat m}
\newcommand{\bh}{\widehat\chi}
\newcommand{\half}{\tfrac12}

\DeclareMathOperator{\atanh}{atanh}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\head}{head}
\DeclareMathOperator{\tail}{tail}
\DeclareMathOperator{\TV}{TV}
\allowdisplaybreaks[1]
\makeatletter
\def\ps@paper{\def\@oddhead{\small\color{ink}Yusuke Watanabe\hfil Separating Bethe minima and clamping\qquad\thepage}%
\let\@evenhead\@oddhead\let\@oddfoot\@empty\let\@evenfoot\@empty}
\makeatother
\title{The Separation Dimension of Bethe Minima\\and the Cost of Clamping}
\author{Yusuke Watanabe}
\date{}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    {\LARGE\@title\par}
    \vspace{.7em}
    {\large\@author\par}
  \end{center}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
We study binary pairwise models on a fixed finite graph. Given
only the bounds \(|\tanh J_e|\le w_e<1\), we choose a common set
of spins to clamp before observing the couplings or fields. We mix
conditional global Bethe minima using the estimated partition
functions. The minimum number of clamps guaranteeing zero magnetization
at zero field for every admissible interaction and every choice of
conditional minimizers equals the separation dimension of the family,
the least number of continuous coordinates needed to distinguish
the global minima of each model. Both equal
the fewest vertex deletions that reduce the weighted nonbacktracking
spectral radius to at most one. On \(25k\) spins
this dimension can be \(k\) even in a zero-field family with two
minima per model and at most one negative Hessian direction.
We characterize the clamp budget for any prescribed accuracy of
zero-field self-response by weighted return walks. A comparison
with one residual ferromagnet gives the leading worst single-site
probability error throughout the crossover from linear to cube-root
response near criticality.
\end{abstract}
\noindent\textbf{Keywords}\quad Bethe free energy, clamping, nonbacktracking walks, susceptibility
\section{Introduction}

Clamping one more binary spin doubles the number of conditional
Bethe problems. The benefit depends on what we want the answers
to reproduce. On a finite graph the exact magnetization vanishes
at zero field by spin reversal. A Bethe minimum can have nonzero
magnetization there. Removing this artifact is a first test.
Predicting how a spin reacts to a small change in its field is a
more demanding one.

Consider five spins on the complete graph \(K_5\), with
\(|\tanh J_e|\le 1/2\) on each edge and \(|h_i|\le\eta\) at each site.
Choose \(r\) spins before seeing the interactions or fields.
For each assignment take a global Bethe minimum on the remaining
graph, then average the answers with weights proportional to the
estimated partition functions. The table gives worst errors over
the box, allowing every choice of minimum at a tie.
\begin{center}
\small
\begin{tabular}{@{}ccccc@{}}
\toprule
Clamps & Free graph & Radius & Probability error & Self-response error\\
\midrule
0 & \(K_5\) & \(3/2\) & \(\Theta(1)\) & \(\infty\)\\
1 & \(K_4\) & \(1\) & \(\Theta(\eta^{1/3})\) & \(\infty\)\\
2 & \(K_3\) & \(1/2\) & \(\Theta(\eta)\) & \(2/7\)\\
3 & \(K_2\) & \(0\) & \(0\) & \(0\)\\
\bottomrule
\end{tabular}
\end{center}
The radius is the residual nonbacktracking radius at the edge
bounds. The fourth column is for probabilities \((1+m_i)/2\) as
\(\eta\downarrow0\). The last measures error in
\(\partial m_i/\partial h_i\) at zero field, whose exact value is
one. Infinity means that errors are unbounded even on inputs
with smooth conditional optima. One clamp rules out spurious
magnetization at zero field for every choice of minimizers. Two suffice for self-response error at most
\(1/2\), while a tolerance of \(1/4\) costs three.

A constant probability prediction of \(1/2\) already has error
\(O(\eta)\) on every fixed graph. It beats the first two rows in
probability error for sufficiently small fields. Its self-response
error is exactly one. The budgets here concern the specified Bethe
procedure. They do not bound the cost of arbitrary estimators.

\subsection{Model, estimator and three operations}
Let \(G=(V,E)\) be a finite simple graph with \(n\ge1\) vertices.
The Gibbs law of \(\sigma\in\{-1,1\}^V\) is proportional to
\(\exp(\sum_{ij\in E}J_{ij}\sigma_i\sigma_j+\sum_i h_i\sigma_i)\).
We \emph{separate} minima by giving them distinct labels within
a model. We \emph{retain} selected magnetizations by fixing their
real values in the optimization. We \emph{clamp} spins by assigning
them signs, solving the residual problems and mixing the results.

\begin{definition}[Interaction box and deletion thresholds]\label{def:radii}
Let \(t_e=\tanh J_e\) range independently over \([-w_e,w_e]\),
where \(0\le w_e<1\). Remove zero upper-weight edges. For \(D\subseteq V\)
let \(G-D\) be the induced graph on \(V\setminus D\). Write
\[
 (\B_w x)_{i\to j}=w_{ij}\sum_{a\sim i,\,a\ne j}x_{a\to i},
 \qquad R_D(w)=\rho(\B_w(G-D)),
\]
using radius zero for an empty operator. Define
\[
 \kw=\min_{R_D(w)\le1}|D|,\qquad
 \ks=\min_{R_D(w)<1}|D|,\qquad
 \fb=\min_{G-D\ {\rm forest}}|D|.
\]
Thus \(\kw\le\ks\le\fb\), since the operator on a forest is nilpotent.
\end{definition}

\begin{definition}[Separation dimension]\label{def:separate}
On the triples \((J,h,b)\) with \(b\) a global minimizer of
\eqref{eq:F}, over the box and all finite fields, let \(\sep\)
be the least \(d\ge0\) admitting a jointly continuous
\(T(J,h,b)\in\R^d\) injective in \(b\) at each fixed \((J,h)\).
We require no extension off this domain.
\end{definition}

\begin{definition}[Risk of a common clamped set]\label{def:risk}
Fix \(D\) before choosing \(J,h\). For each assignment \(s\) to \(D\),
let \(\Lambda_s\) be the optimal conditional Bethe log partition
estimate including all constant terms, and \(m^s\) a minimizing
magnetization extended by \(s\) on \(D\). Put
\begin{equation}\label{eq:risk}
 q_s=\frac{e^{\Lambda_s}}{\sum_{s'}e^{\Lambda_{s'}}},\qquad
 \mh=\sum_s q_s m^s,\qquad
 E_D(\eta;w)=\half
 \sup_{\substack{|t|\le w,\ \|h\|_\infty\le\eta\\
            \text{choices of minimizers}}}\|\mh-m^{\rm ex}\|_\infty .
\end{equation}
Here \(m^{\rm ex}\) is the exact Gibbs magnetization, \(1/2\) converts
to probability error and the supremum includes all choices at ties.
\end{definition}

\subsection{Separation and spontaneous magnetization}

Two minima of one model differ at some site, but the choice of
site can jump as the model varies. Without continuity a single bit
could label the pair. We allow the statistic to use the full model
and require it to track the minimizing beliefs continuously.

\begin{mainthm}[Separation and weak-field error]\label{thm:main}
For every finite simple graph and interaction box,
\begin{equation}\label{eq:main}
 \boxed{\displaystyle
 \sep=\kw=\min\{|D|:E_D(0;w)=0\}
          =\min\{|D|:\lim_{\eta\downarrow0}E_D(\eta;w)=0\}.}
\end{equation}
Both error conditions are equivalent to \(R_D(w)\le1\), in which
case \(m_D\) separates all interior stationary points of each model.
Restricting to zero-field models that can be made ferromagnetic
by spin reversals leaves \(\sep=\kw\).

In particular, for every integer \(k\ge1\) take
\begin{equation}\label{eq:opening}
            G=K_{25k},\qquad w_e=(24k-2)^{-1}.
\end{equation}
The maximum negative index at an interior stationary point is one.
Even on the zero-field subfamily with exactly three nondegenerate
interior stationary points, two global minima and a saddle, \(\sep=k\).
\end{mainthm}

For \(\kw>0\) there is a compact family on which every continuous
statistic of dimension below \(\kw\) incurs worst Euclidean
reconstruction error bounded away from zero. The decoder may be
discontinuous and may know the entire model
(Section~\ref{sec:dim}). With signs prescribed in \eqref{eq:opening},
one linear statistic suffices. A similar gap between index and
dimension occurs on cubic graphs (Theorem~\ref{thm:one} and
Appendix~\ref{app:regular}).

\subsection{Probability error and response}
To state the quantitative comparison, delete the clamped vertices
and their incident interactions. Put \(t=w\) on the remaining
edges and \(h_i=\eta\) at every remaining site. Let \(M_D(\eta;w)\)
be the largest site magnetization at the greatest belief propagation
(BP) fixed point of this ferromagnet, zero on the empty graph.
Set \(b_j=\tanh(j\eta)\) for integers \(j\ge0\).

\begin{mainthm}[Comparison with a residual ferromagnet]\label{thm:box}
For every \(D\), \(r=|D|\), and every \(\eta\ge0\),
\begin{equation}\label{eq:box}
 \boxed{\displaystyle [M_D-b_{n-r}]_+\le 2E_D(\eta;w)
                       \le(1-b_n)M_D+2b_n.}
\end{equation}
In particular \(2E_D(0;w)=M_D(0;w)\). If \(G-D\) is a forest,
\(E_D=0\) at every field strength.
\end{mainthm}

The lower bound sets every coupling incident to \(D\) to zero.
Then all assignments leave the same residual model. This argument
requires the freedom to disconnect the fixed spins and gives no
such lower bound for interactions bounded away from zero. At zero
field the comparison is exact. Its uncertainty in \(2E_D\) is at
most \(2b_n+b_{n-r}\), so it determines the leading term when
\(n\eta=o(M_D)\). For larger \(n\eta\) the interval can cover most
of the possible range. Appendix~\ref{app:sharp} gives a refinement.

\begin{mainthm}[Clamp budgets and critical scaling]\label{thm:budget}
For fixed \(G,w\), a fixed integer \(0\le r\le n\), and any joint
limit \(0<u\le1,\ u\to1,\ \eta\downarrow0\) with \(\eta>0\),
\begin{equation}\label{eq:budgets}
 \min_{|D|\le r}E_D(\eta;uw)=
 \begin{cases}
 \Theta(1), &r<\kw,\\
 \Theta\big(\min\{\eta/(1-u),\,\eta^{1/3}\}\big), &\kw\le r<\ks,\\
 \Theta(\eta), &\ks\le r<\fb,\\
 0, &r\ge\fb .
 \end{cases}
\end{equation}
At \(u=1\) take \(\eta/(1-u)=+\infty\). Empty ranges are omitted.
The least budget for bounded worst zero-field susceptibility error
over inputs with \(R_D(|t|)<1\) is \(\ks\). For a given \(D\),
the estimator is exact for every field and admissible interaction
if and only if \(G-D\) is a forest.

Over all \(|t|\le w\) with \(R_D(|t|)<1\), the least number of clamps guaranteeing
\(\max_i|\partial_{h_i}\mh_i(0)-1|\le\delta\), for \(0\le\delta<\infty\),
is
\begin{equation}\label{eq:self}
 \boxed{\self(\delta)=\min\{|D|:R_D(w)<1,\,
              \max_i\ret_i(V\setminus D)\le\delta\}.}
\end{equation}
Here \(\ret_i(U)\) sums the products of the upper weights along
all nonempty nonbacktracking walks from \(i\) back to \(i\) in
\(G[U]\), and is zero for \(i\notin U\).
\end{mainthm}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \a/\b/\tone in {0/2.72/12,2.72/5.77/26,5.77/8.59/40,8.59/11.55/57}
   \fill[ink!\tone] (\a,.1) rectangle (\b,.25);
\draw[->] (0,.07)--(11.88,.07) node[right] {\(r\)};
\foreach \a/\b in {2.72/\kw,5.77/\ks,8.59/\fb}{
 \draw[ink,thick] (\a,-.05)--(\a,.48);
 \node[below] at (\a,-.05) {\(\b\)};}
\foreach \i/\term/\lab in {1.36/{\Theta(1)}/{Persistent},4.245/{\Theta(\eta^{1/3})}/{Critical},7.18/{\Theta(\eta)}/{Linear},10.07/0/{Exact}}{
 \node at (\i,.67) {\(\term\)};
 \node[font=\footnotesize] at (\i,1.22) {\lab};}
\end{tikzpicture}
\caption{Optimal worst probability error at the endpoint \(u=1\)
as the clamp budget \(r\) increases. Each threshold belongs to
the interval on its right. Widths are schematic and thresholds can
coincide.}\label{fig:budgets}
\end{figure}

\paragraph{When the critical range occurs.}
For almost every choice of weights on a fixed support,
\(\kw=\ks\). Indeed \(R_D(\lambda w)=\lambda R_D(w)\), so on
each positive ray a given set \(D\) hits radius one at most once.
Polar integration and the finite union over \(D\) give a set of
Lebesgue measure zero. Even the forest threshold can coincide with
these two. The second line of \eqref{eq:budgets} describes what
happens \emph{near} a critical endpoint. When \(R_D(w)=1\),
the crossover for the box \(uw\) occurs at
\(\eta\asymp(1-u)^{3/2}\). Theorem~\ref{thm:critical} gives its
leading coefficient along every approach from \(u\le1\) on the
fixed graph.

\paragraph{Reading the five-spin example.}
With \(s\ge2\) sites left, the row sum is \((s-2)/2\).
After two clamps each vertex of the remaining triangle admits two
return walks of length \(3j\) for each \(j\ge1\), giving
\(2\sum_{j\ge1}2^{-3j}=2/7\). This yields the last column on
page~1. Self-response alone does not test cross-site effects.
For example, ignoring all interactions and returning
\(\tanh h_i\) gives the correct diagonal at zero field.
Section~\ref{sec:response} also treats the full susceptibility
error, which determines the first-order probability error.

\subsection{Relation to earlier work}
\paragraph{Geometry and deletion.}
The Bethe--zeta formula of Watanabe and Fukumizu~\cite{wf09,wf}
relates the Hessian to a nonbacktracking determinant. Their strict
radius test already gives convexity after edge elimination and
uniqueness~\cite[Theorem 21]{wf}. Other sufficient tests use
diagonal dominance or an edge decomposition~\cite{lkp}. Uniqueness
for prescribed signs is studied in~\cite{signed}.
Weller and Jebara~\cite[Lemma 11]{wj}
proved convexity after retaining enough singleton marginals to leave
at most one cycle. Morone and Makse~\cite[Eqs.~(1)--(2)]{mm} used
vertex deletion to bring a nonbacktracking radius down to one in
optimal percolation.

\paragraph{Conditioning and error bounds.}
Eaton and Ghahramani~\cite{eaton} describe conditional BP with
partition-weighted mixing and recursive choices. Mpower and the
pseudo-greedy rule are due to Weller and Jebara~\cite{wj} and Weller
and Domke~\cite{wd}. The nonlinear comparison for a single message
is a binary form of the error propagation bounds in
Ihler, Fisher and Willsky~\cite[Theorems 8 and 16]{ihler} and
Shi, Schonfeld and Tuninetti~\cite{shi}. For the estimator here
we must also control the change of assignment weights and compare
to the exact finite-graph marginal. The lower bound in
Theorem~\ref{thm:box} uses the freedom to disconnect the clamped set.

\paragraph{Response.}
Nonbacktracking walk sums bound zero-field ferromagnetic correlations
\cite[Theorem 2.2 and Corollary 2.3]{saade}. Divergent self-responses
and diagonal consistency are studied in~\cite{ricci,yasuda}.
Projection onto the leading nonbacktracking mode also appears
in network critical phenomena~\cite{timar}. The cubic critical
equation has precedents on the Bethe lattice
\cite[\S4.8]{baxter} and on a finite core with uniform interactions
\cite[\S4.3, Eq.~(4.2)]{rigidity}. The zero-field cubic coefficient on graph covers also occurs
in~\cite{covers}.

\paragraph{Contributions.}
The strict radius test supplies a starting point for an upper
bound. We show that strict convexity on the relevant fibers persists
at equality, and use a sphere of minimizing beliefs to force a
collision for every continuous statistic of smaller dimension.
The return-walk sum determines the exact self-response tolerance.
The critical calculation transfers the leading term of one
ferromagnetic fixed point to the error against the finite Gibbs
law after mixing over assignments and maximizing over signed models.

\paragraph{Guide to the paper.}
Section~\ref{sec:bethe} gives the radius test.
Section~\ref{sec:dim} proves the separation equality and reduces
the example in Theorem~\ref{thm:main} to Theorem~\ref{thm:one}, proved
in Appendix~\ref{app:regular}. Section~\ref{sec:error} proves
Theorem~\ref{thm:box} and the error equality in Theorem~\ref{thm:main}. Section~\ref{sec:response} proves
Theorem~\ref{thm:budget} and the critical coefficient.
Section~\ref{sec:select} compares one and two clamps on the
same interaction boxes, then tests selection at fixed budgets.
Section~\ref{sec:discussion} discusses limitations. Appendices~\ref{app:regular}--\ref{app:unrestricted}
concern dimension, Appendices~\ref{app:sharp}--\ref{app:cycles}
give further error bounds, and Appendix~\ref{app:example} reports
the experiments. A companion manuscript~\cite{companion} treats
Kikuchi region families. Its independent-slice result uses the
single-slice argument of Section~\ref{sec:dim}.

\section{Binary Bethe geometry}\label{sec:bethe}

Lemma~\ref{lem:radius} turns curvature at zero magnetization into
a test on the nonbacktracking radius. Lemma~\ref{lem:plus} identifies
the ferromagnetic minimizer used both in the separation argument
and in the comparison defining \(M_D\).

\subsection{Elimination and the message equations}
Write \(\cL\) for the compact polytope of normalized nonnegative vertex
and edge tables with the prescribed marginalizations. Its relative
interior consists of strictly positive tables. A positive belief
has all cells positive, whereas a positive magnetization has every
mean positive. A minimum always refers to a global minimum unless
qualified. The negative index of a symmetric form counts strictly
negative eigenvalues with multiplicities. Use the affine coordinates
\(m_i=\langle\sigma_i\rangle\), \(c_{ij}=\langle\sigma_i\sigma_j\rangle\),
so that \(4b_{ij}(x,y)=1+xm_i+ym_j+xyc_{ij}\).
With \(d_i=\deg i\) and Shannon entropy \(H\) in nats, the free energy is
\begin{equation}\label{eq:F}
 {\cal F}(b)=-\sum_{ij}J_{ij}c_{ij}-h^\top m
             -\sum_{ij}H(b_{ij})+\sum_i(d_i-1)H(b_i).
\end{equation}
The feasible interval for \(c_{ij}\) has endpoints
\(-1+|m_i+m_j|\) and \(1-|m_i-m_j|\). Minimizing in each such
interval is unique by strict convexity, including the trivial case of
a singleton. Continuity of the endpoints and compactness give a
continuous minimizing section, denoted \(\Psi_J(m)\), on the closed
cube. Write \(F_{J,h}(m)={\cal F}(\Psi_J(m))\).

\begin{lemma}\label{lem:interior}
Every global minimizer of \eqref{eq:F} is interior. On the open cube
the minimizing section is analytic. Interior stationary points
correspond one-to-one under edge elimination, which preserves the
negative index and nullity of the Hessian.
\end{lemma}
\begin{proof}
If spin \(i\) is deterministic, flip it independently with probability
\(\eps\) and replace each incident table by the product of the new
marginals. The old tables were also products. The gain in Bethe
entropy is \(H(\eps,1-\eps)\) and the energy change is \(O(\eps)\).
For interior vertex marginals a boundary edge table can be moved
towards the product table with infinite inward derivative of entropy.
Thus a minimum is interior. The edge second derivatives are strictly
positive there. The implicit function theorem and the Hessian Schur
complement in the edge coordinates give the remaining assertions.
\end{proof}

At fixed interior \(m\) the minimizing edge law has the unique form
\[
 b_{ij}(x,y)\ \propto\ \exp(J_{ij}xy+a_{i|j}x+a_{j|i}y).
\]
Define \(\xi_i=\atanh m_i\), \(\phi_t(x)=\atanh(t\tanh x)\), and sent
fields \(p_{i\to j}=\phi_{t_{ij}}(a_{i|j})\).
Taking the edge marginal gives \(a_{i|j}=\xi_i-p_{j\to i}\).
The derivative of the optimized edge term with respect to \(m_i\)
is \(a_{i|j}\) by Legendre duality. Consequently
\begin{equation}\label{eq:grad}
  \partial_i F_{J,h}=\xi_i-h_i-\sum_{j\sim i}p_{j\to i}.
\end{equation}
Let \(S\) denote nonbacktracking summation without edge weights, so
\(\B_t=\diag(t)S\), with each weight repeated on both orientations.
For an arc \(e=i\to j\), denote its reverse by \(\bar e\).
The stationary equations are precisely
\begin{equation}\label{eq:bp}
 p_e=\phi_{t_e}(h_i+(Sp)_e),\qquad
 m_i=\tanh\Big(h_i+\sum_{e:\head(e)=i}p_e\Big).
\end{equation}
Conversely these equations determine the edge laws just displayed
and hence an interior stationary point. At \(t_e=0\) the optimal edge
law is a product and its contributions cancel the associated degree
terms. This justifies removal of zero edges after elimination.

\subsection{The reduced Hessian}
Set \(v_i=1-m_i^2\), and let \(\gamma_{ij}\) denote the Pearson correlation
of the optimizing edge law. For symmetric edge weights \(z\) of
modulus less than one define \(A(z)\) by
\begin{equation}\label{eq:A}
 A(z)[x]=\sum_i x_i^2+\sum_{ij}
     \frac{z_{ij}^2(x_i^2+x_j^2)-2z_{ij}x_ix_j}{1-z_{ij}^2}.
\end{equation}
The Hessian of the optimized edge term is the inverse covariance
matrix of its two spins. Subtracting the duplicate singleton
contributions gives
\begin{equation}\label{eq:scale}
 D^2 F_{J,h}(m)[\delta m]=A(\gamma)[x],\qquad x_i=\delta m_i/\sqrt{v_i}.
\end{equation}
For \(u=\tanh a_{i|j}\), \(v=\tanh a_{j|i}\), \(t=t_{ij}\),
summing the four cells gives
\begin{equation}\label{eq:corr}
 m_i=\frac{u+tv}{1+tuv},\quad m_j=\frac{v+tu}{1+tuv},\qquad
 \gamma_{ij}=t\sqrt{\frac{1-u^2}{1-t^2u^2}}\sqrt{\frac{1-v^2}{1-t^2v^2}} .
\end{equation}
In particular \(|\gamma_{ij}|\le|t|\), with equality for \(t\ne0\) only
at \(m_i=m_j=0\). Also
\(\phi_t'(a_{i|j})=\gamma_{ij}\sqrt{v_i/v_j}\). Thus at a stationary
point the derivative of the message update is similar to \(\B_\gamma\)
by diagonal scaling on arc heads.

\begin{lemma}[Sign of sent fields]\label{lem:flux}
Suppose \(0<t_e<1\), \(h_i\ge0\), \(\xi_i=h_i+\sum_{\head(e)=i}p_e\ge0\),
and \(p_e=\phi_{t_e}(\xi_{\tail(e)}-p_{\bar e})\).
Then every \(p_e\ge0\). The same holds for the maps \(x\mapsto t_ex\).
\end{lemma}
\begin{proof}
A negative output would force a strict loss of negative mass
somewhere, whereas the total sent and received masses coincide.
At vertex \(i\) write \(P_i\) for the sum of positive inputs and
\(N_i\) for the absolute sum of negative inputs. A negative output
requires a reverse input \(p>\xi_i\), and has magnitude strictly less
than \(p-\xi_i\). If such an output exists, the outgoing negative mass \(N_i^{\rm out}\) satisfies
\[
 N_i^{\rm out}<\sum_{p>\xi_i}(p-\xi_i)
         \le P_i-\xi_i=N_i-h_i\le N_i .
\]
The second inequality uses at least one subtraction of \(\xi_i\ge0\).
Otherwise \(N_i^{\rm out}=0\le N_i\).
Since \(\sum_i N_i^{\rm out}=\sum_i N_i\), strict inequality
at even one vertex is impossible.
\end{proof}

\begin{lemma}[Reduction to a core]\label{lem:core}
On a connected positive-weight support, peeling vertices of degree
at most one preserves the nonzero spectrum with algebraic multiplicity.
A nonempty core is either a cycle of radius less than one or has
irreducible nonbacktracking operator.
\end{lemma}
\begin{proof}
Removing a leaf deletes two arc states in singleton
acyclic components. These contribute only nilpotent diagonal blocks of the nonbacktracking operator, as no
closed nonbacktracking walk uses a leaf. The remaining core of a
connected graph, when nonempty, is connected. A cycle has radius
strictly below one for weights less than one. On any other connected
core the directed nonbacktracking graph is strongly connected.
Indeed, after removal of an edge each endpoint can reach a cycle
without that edge. For a bridge this holds on both sides by the
degree bound, and otherwise a cycle remains by the edge count.
Take a shortest path to a cycle,
traverse the cycle, and return on that path to reverse the original
arc without an immediate reversal. Connectivity
then gives the assertion.
\end{proof}

\begin{lemma}[Radius and curvature]\label{lem:radius}
For \(0\le z_e<1\),
\[
 A(z)\succ0\ \Longleftrightarrow\ \rho(\B_z)<1,\qquad
 A(z)\succeq0\ \Longleftrightarrow\ \rho(\B_z)\le1.
\]
At equality a connected positive-weight component of radius one has
a one-dimensional kernel with a strictly positive generator.
\end{lemma}
\begin{proof}
Consider linear messages \(p_{i\to j}=z_{ij}(\xi_i-p_{j\to i})\),
where \(\xi_i=h_i+\sum_{\head(e)=i}p_e\). Solving each reverse pair gives
\[
 p_{i\to j}=\frac{z_{ij}\xi_i-z_{ij}^2 \xi_j}{1-z_{ij}^2},
 \qquad A(z)\xi=h.
\]
At \(h=0\) the kernels of \(A(z)\) and \(I-\B_z\) are therefore
isomorphic. Starting from zero weights and scaling up proves positive
definiteness below radius one and semidefiniteness at one.

For the converse work on a connected component of positive edges.
The off-diagonal entries of \(A\) are negative on the edges. Its least
eigenvalue is simple with a positive eigenvector, by applying
Perron--Frobenius to a large scalar multiple of the identity minus
\(A\). If the least eigenvalue is nonnegative, take that eigenvector
as \(\xi\), so \(h=A\xi\ge0\). Lemma~\ref{lem:flux} gives \(p\ge0\).
If the eigenvalue is positive, \(p=\B_z p+(z_e h_{\tail(e)})_e\)
implies radius less than one. If it is zero, \(p\ne0\) is a nonnegative
fixed vector. Messages directed in from peeled trees vanish by
induction, and those going out are determined by the core. Hence
the restriction to the core is nonzero. Irreducibility there implies
radius one. Isolated vertices contribute a unit diagonal.
\end{proof}

\subsection{Zero-field ferromagnets}
\begin{lemma}\label{lem:plus}
At zero field with \(0\le t\le w\), there is a unique global minimizer
with nonnegative magnetizations. Its magnetizations vary continuously
with \(t\), including at zero edges. They are strictly positive on
components of radius greater than one and zero on the others.
\end{lemma}
\begin{proof}
It suffices to analyze connected components after dropping zero edges.
On a connected positive support the off-diagonal entries of
\(D^2 F_{J,0}\) are strictly negative on edges and zero elsewhere,
by \eqref{eq:A}--\eqref{eq:corr}. In particular
\(F(m\vee m')+F(m\wedge m')\le F(m)+F(m')\).
Indeed, integrate the mixed derivative on the rectangle spanned
from \(m\wedge m'\) by the disjointly supported increments
\((m-m')_+\) and \((m'-m)_+\). Applying this to a minimizer and its
negative produces a nonnegative minimizer. A nonzero nonnegative
stationary point is strictly positive, since the difference of the
gradients there and at zero is the integrated Hessian applied to \(m\).
At a zero coordinate the resulting equation forces all its neighbors
to vanish.

If the radius exceeds one, zero has a negative direction by
Lemma~\ref{lem:radius}. For a strictly positive minimizer the messages
are nonnegative by Lemma~\ref{lem:flux}. Their core restriction is
nonzero and strictly positive by irreducibility. On the core the
positive fixed point is unique. Indeed \(\phi_t\) is strictly concave
on the positive half-line for \(0<t<1\). For two different positive solutions \(p,p'\) exchange
their roles if necessary so that \(c=\max_e p_e/p'_e>1\).
Monotonicity and strict concavity give \(p_e<c p'_e\) at every
core arc, contradicting equality at a maximizing coordinate. The tree messages are then
determined. If the radius is at most one there is no nonzero
nonnegative solution, since on a positive core \(p<\B_t p\) would
force radius greater than one. A tree has only the zero solution.
These arguments also show that the greatest fixed point, obtained
by decreasing iteration from \(p_e=\atanh t_e\), gives the stated
minimizer. Zero edges give independent components. Finally every
limit point of these choices on the compact local polytope is again
a nonnegative global minimizer, so uniqueness proves continuity.
\end{proof}

\section{The dimension of a family of minima}\label{sec:dim}

\subsection{What can be retained on a fixed set}
\begin{prop}\label{prop:fiber}
For a prescribed \(D\subseteq V\), the following are equivalent.
\begin{enumerate}
\item \(R_D(w)\le1\).
\item For every admissible model, \(F_{J,h}\) is strictly convex on
each open-cube fiber of \(m_D\).
\item For every admissible model one can add a function of \(m_D\)
to make \(F_{J,h}\) convex on the closed cube.
\end{enumerate}
In the third assertion one common correction works for all models.
\end{prop}
\begin{proof}
Assume the first condition. On a nonconstant line in a fiber let
\(I\subseteq V\setminus D\) be the support of its direction.
An edge with only one endpoint in \(I\) contributes a nonnegative
quantity to \eqref{eq:A}. On internal edges replacing \(\gamma,x\) by
\(|\gamma|,|x|\) can only decrease the form. The resulting restriction
is nonnegative by Lemma~\ref{lem:radius} and entrywise monotonicity
of the radius. Except at finitely many parameters, every \(m_i\)
for \(i\in I\) is nonzero. By \eqref{eq:corr}, at each such parameter
there is \(a<1\) with \(|\gamma_e|\le a w_e\) on all internal edges.
The restricted form is then positive definite. Integrating along
the line proves strict convexity, including when \(R_D=1\).

For the correction write \(f(m)=-H((1+m)/2,(1-m)/2)\).
Its second variation is \(x_i^2\) at site \(i\). Charge each edge
incident to \(D\) to one endpoint \(i\in D\). Writing \(\gamma=\gamma_{ij}\), the sum of the edge
term and a copy of this second variation is
\[
 x_i^2+\frac{\gamma^2(x_i^2+x_j^2)-2\gamma x_ix_j}{1-\gamma^2}
      =\frac{(x_i-\gamma x_j)^2}{1-\gamma^2}.
\]
Thus adding \(\sum_{i\in D}(d_i-1)_+ f(m_i)\) suffices. Continuity
extends convexity to the closed cube.

Conversely if \(R_D>1\), put \(t_e=w_e\) inside \(V\setminus D\) and
zero elsewhere, with zero fields. At zero magnetization the residual
Hessian is \(A(w|_{G-D})\) and has a negative eigenvalue. The fiber
\(m_D=0\) remains nonconvex under every proposed correction.
\end{proof}

Call the minimum support size in part 3 the \emph{additive correction
dimension} \(\corr\). Proposition~\ref{prop:fiber} gives \(\corr=\kw\).
The correction convexifies the reduced energy, a different calculation
from mixing clamped optima.

\begin{cor}\label{cor:upper}
If \(R_D(w)\le1\), projection onto \(m_D\) distinguishes all
interior stationary points of any one model. In particular
\(\sep\le\kw\).
\end{cor}
\begin{proof}
If two interior stationary points of the
same model agree on \(m_D\) with \(R_D\le1\), they are stationary in
the same strictly convex fiber and hence identical. In fact each is
the unique minimizer of its fiber, also allowing the closed boundary,
by convexity along segments from that interior point and uniqueness of
the minimizing edge laws.
\end{proof}

\subsection{A sphere of minimizers}
\begin{lemma}\label{lem:sphere}
For \(1\le k\le\kw\) there is a continuous family on \(S^{k-1}\)
of zero-field models \(J(\omega)\) and minimizing magnetizations \(m(\omega)\)
such that
\[
 J(-\omega)=J(\omega),\qquad m(-\omega)=-m(\omega),\qquad m(\omega)\ne0 .
\]
Each model becomes ferromagnetic by spin flips.
\end{lemma}
\begin{proof}
Choose distinct real numbers \(s_i\), one per vertex. For
\(\omega\in S^{k-1}\) set \(P_\omega(s)=\sum_{\ell=0}^{k-1}\omega_{\ell+1}s^\ell\).
For each \(k\)-set \(I\) the continuous function
\(\max_{i\in I}|P_\omega(s_i)|\) has positive minimum on the sphere.
Let \(\gamma>0\) be the smallest of these minima. Put
\begin{equation}\label{eq:sphere}
 g_i(\omega)=\max(-1,\min(1,P_\omega(s_i)/\gamma)),\qquad
 \tanh J_{ij}(\omega)=w_{ij}g_i(\omega)g_j(\omega).
\end{equation}
The \(g_i\) are odd and at most \(k-1\) are unsaturated.
The saturated vertices alone have radius greater than one at the
upper weights, since deleting the others costs less than \(\kw\).

Take the nonnegative minimizing magnetization \(m^+\) at absolute
couplings. Lemma~\ref{lem:plus} implies that it varies continuously
and is nonzero. Set \(m_i(\omega)=\sgn(g_i(\omega))m_i^+\). Where \(g_i=0\)
the spin decouples and its magnetization vanishes, so the product is
continuous. The change of spin variables preserves the variational
problem and gives the required odd family.
\end{proof}

\begin{proof}[Proof of the separation assertion in Theorem~\ref{thm:main}]
Corollary~\ref{cor:upper} supplies the upper bound. For
\(k=\kw>0\) compose any proposed statistic with
\(\omega\mapsto(J(\omega),0,\Psi_{J(\omega)}(m(\omega)))\).
If its output dimension is less than \(k\), Borsuk--Ulam~\cite{borsuk}
gives equal outputs at antipodes. These inputs have exactly the same
model and different minimizing beliefs. This proves the reverse
inequality \(\sep\ge\kw\), even if only zero-field, spin-flippable
models are tested. For \(k=0\) the upper bound suffices.
\end{proof}

The obstruction is robust to approximate reconstruction. On this
compact sphere, \(c=\min_\omega\|m(\omega)\|_2>0\). Given an output that agrees
at antipodes, even a decoder that also knows the entire model must
incur Euclidean error at least \(c\) at one of them. No continuity
of the decoder is required.

The inference equality in Theorem~\ref{thm:main} will follow from
Theorem~\ref{thm:box} at the end of Section~\ref{sec:error}.

\subsection{One negative direction}
\begin{theorem}\label{thm:one}
The complete graphs in \eqref{eq:opening} satisfy the index and
separation assertions of Theorem~\ref{thm:main}. Even a nonzero
nonnegative combination of interior stationary Hessians in the
common affine coordinates has at most one nonpositive eigenvalue.
With edge signs prescribed, one linear statistic of the magnetizations
separates all interior stationary points for every allowed choice of
strengths and fields.
\end{theorem}

To see why the spectral and topological conclusions differ, on \(s\ge2\)
remaining vertices the upper-weight operator has constant row sum
\((s-2)/(24k-2)\). So \((\kw,\ks,\fb)=(k,k+1,25k-2)\). For each fixed \(k\),
Theorem~\ref{thm:budget} at \(u=1\) gives
\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Clamps on \(K_{25k}\) & \(k\) & \(k+1\) & \(25k-2\)\\
\midrule
Worst probability error as \(\eta\downarrow0\)
 & \(\Theta(\eta^{1/3})\) & \(\Theta(\eta)\) & \(0\)\\
\bottomrule
\end{tabular}
\end{center}
The ordinary Laplacian of the complete graph has gap \(25k\). This controls all
but one direction of curvature at once. Appendix~\ref{app:regular}
proves the index bound, the fixed-sign assertion and the count of
stationary points on the sphere. It also gives a sparse example.
On connected cubic graphs with Laplacian gap at least \(0.15\) and
uniform upper weight \(0.501\), one still has index at most one, but
the separation dimension is at least \(\lceil 2n/1505\rceil\).
There are arbitrarily large such graphs by the random regular graph
eigenvalue theorem~\cite[Theorem 1]{bordenave}. On this sparse family,
for fixed \(0<\theta<2/1505\), any statistic of at most \(\theta n\)
continuous coordinates incurs worst mean squared reconstruction
error per vertex bounded away from zero uniformly in \(n\).
Appendix~\ref{app:regular} also gives an energy barrier of order \(n\)
on the witnessing family.

\begin{remark}
With unrestricted finite interaction strengths, \(\sep\) equals the
minimum number of vertex deletions to a pseudoforest. The largest
ratio of this dimension to a positive maximum negative index has
order \(\log n\). Appendix~\ref{app:unrestricted} gives the proof.
\end{remark}

\section{A finite-field bound valid on both sides of criticality}\label{sec:error}

\subsection{The cost of conditioning}
Fix \(D\) and let \(U=V\setminus D\). For an assignment
\(s\in\{-1,1\}^D\) write
\[
 h_i^s=h_i+\sum_{j\in D:\,ij\in E}J_{ij}s_j,\qquad
 C_s=\sum_{i\in D}h_i s_i+\sum_{ij\in E(D)}J_{ij}s_is_j.
\]
On \(G[U]\) define \({\cal F}_s={\cal F}_{J_U,h^s}-C_s\) and
\(\Lambda_s=-\min{\cal F}_s\). The constant \(C_s\) affects the weights
in \eqref{eq:risk} even though it does not affect a conditional
minimizer. If \(R_D\le1\), each edge-minimized slice is convex, with
a unique minimum. Conversely if \(R_D>1\) the counterexample in
Proposition~\ref{prop:fiber} makes every slice nonconvex. Thus
\(2^{\kw}\) is the smallest number of slices in a full enumeration
using one common set and guaranteeing convex reduced subproblems.
This enumeration count does not address adaptive splitting or
symmetries between assignments.

For fixed conditional tables, assignment masses \(q_s\) minimize
\[
       \sum_s q_s\log q_s+\sum_s q_s{\cal F}_s
\]
at \(q_s\propto\exp(-{\cal F}_s)\). The minimum is
\(-\log\sum_s\exp(-{\cal F}_s)\), strictly increasing in each
\({\cal F}_s\). Minimizing the slices therefore gives precisely
\eqref{eq:risk}. Equivalently, the chain rule for entropy gives
this objective when every residual region includes the same clamped
variables and their joint entropy is counted once. The slices in
this application share their internal couplings.

\subsection{One comparison model}\label{sec:ferro}
All operators in this section act on the residual
graph unless indicated otherwise. The ferromagnet used for comparison
has a monotone sent-field update
\begin{equation}\label{eq:T}
 ({\cal T}p)_e=\phi_{w_e}\big(\eta+(Sp)_e\big).
\end{equation}
Its iterates from \((\atanh w_e)_e\) decrease to a fixed point \(p^+\)
dominating every fixed point, including those with negative messages. At \(\eta>0\)
it is the only nonnegative fixed point. Indeed each component is
concave on the nonnegative cone and strictly positive at zero, so
\(\mathcal T(cp)<c\mathcal T(p)\) for \(c>1\). Use the maximal
component ratio as in Lemma~\ref{lem:plus}. The comparison quantity is
\[
 M_D=\max_{i\in V\setminus D}
          \tanh\left(\eta+\sum_{\head(e)=i}p_e^+\right).
\]
The maximal solution realizes a global Bethe minimum in the
ferromagnet with nonnegative fields~\cite[Theorem 3.4]{koehler}.
The all-ones cavity initialization there corresponds to the upper
initialization in \eqref{eq:T}. At zero field this conclusion also
follows from Lemma~\ref{lem:plus}.

\subsection{Two comparisons under field reversal}
The scalar inequality
\begin{equation}\label{eq:half}
 \half|\phi_t(x)-\phi_t(y)|\le \phi_{|t|}(|x-y|/2)
\end{equation}
follows by integrating the absolute derivative. It is even and
nonincreasing on the positive half-line, so a centered interval has
maximal integral among intervals of a given length. The same holds
for \(\tanh\). This is the binary field version of the message
perturbation comparison in~\cite{ihler}.

Fix an admissible \((J,h)\) and a minimizing belief in every slice.
At \(-h\), select in slice \(s\) the spin reversal of the belief
chosen at \(h\) in slice \(-s\). Denote the two systems by superscripts
\(+\) and \(-\) in this comparison. Their mixtures satisfy
\(\mh^-=-\mh^+\). This pairing is permissible even at \(h=0\),
where the two choices of minimizer may differ. The comparison
uses the same assignment to control the conditional beliefs and
opposite assignments to control the change in their weights.

\begin{lemma}\label{lem:within}
For every assignment \(s\), \(\|m^{s,+}-m^{s,-}\|_\infty/2\le M_D\).
\end{lemma}
\begin{proof}
Compare the two solutions at the \emph{same} \(s\).
The boundary contribution \(\sum_{j\in D}J_{ij}s_j\) to the
effective field is identical, so the absolute half-difference
of the effective fields is at most \(\eta\). By
\eqref{eq:bp} and \eqref{eq:half} the vector \(d\) of absolute
half-differences of sent fields satisfies \(d\le\mathcal T d\).
It is bounded by the initial upper vector and therefore by every
upper iterate. Apply the analogous scalar inequality at each vertex
with \(d\le p^+\). On fixed coordinates the difference is zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:box}]
Each feasible slice belief changes its field contribution by at most
\(2n\eta\), including the constant term on \(D\). Taking optima
gives \(|\Lambda_s^+-\Lambda_s^-|\le2n\eta\). The two normalizing sums agree
since \(\Lambda_s^-=\Lambda_{-s}^+\). Thus the ratio of the two weights lies
in \([e^{-2n\eta},e^{2n\eta}]\), implying
\[
 |q_s^+-q_s^-|\le b_n(q_s^++q_s^-),\qquad
 v=\TV(q^+,q^-)\le b_n .
\]
Use Lemma~\ref{lem:within} on the common mass
\(\sum_s\min(q_s^+,q_s^-)=1-v\) and the spin bound on the remainder.
Then
\begin{equation}\label{eq:TV}
 \|\mh^+\|_\infty=\half\|\mh^+-\mh^-\|_\infty
             \le (1-v)M_D+v\le (1-b_n)M_D+b_n.
\end{equation}
The same likelihood-ratio argument on the exact Gibbs distributions
at \(h\) and \(-h\) gives \(\|m^{\rm ex}\|_\infty\le b_n\).
This proves the upper bound, and uses no differentiation of
possibly nonsmooth optimal values.

For the lower bound set every coupling incident to \(D\) to zero.
Put the other couplings at their positive bounds and take uniform
field \(\eta\). Every slice can use the greatest ferromagnetic
solution, giving magnetization \(M_D\) at a common site if the
residual graph is nonempty. The exact residual magnetization is
bounded by \(b_{n-r}\), now on only \(n-r\) spins. This proves
the lower bound. On a forest the consistent product of the edge
laws times the singleton laws to powers \(1-d_i\), using residual
degrees and positive tables, is a normalized distribution by leaf
removal. This includes a singleton factor at each isolated vertex. Its entropy equals the Bethe entropy
and the Gibbs law has this factorization. Each slice therefore gives
the exact marginals and normalizer, so mixing is exact.
\end{proof}

\begin{proof}[Proof of the error assertion in Theorem~\ref{thm:main}]
At zero field Lemma~\ref{lem:plus} gives \(M_D(0;w)>0\) precisely
when \(R_D>1\). Right continuity at zero follows because
the maximal fixed point decreases as \(\eta\downarrow0\) to a zero-field solution dominating
the greatest zero-field one, hence to that solution. Both bounds
in \eqref{eq:box} converge to \(M_D(0;w)\) for \(2E_D\).
Minimizing the size of \(D\) for which this vanishes proves
\eqref{eq:main}.
\end{proof}

\paragraph{The role of ties.}
At zero field, if \(D\ne\varnothing\), each assignment \(s\) has a
distinct partner \(-s\) of equal weight. Choosing spin-reversed
minimizers in each pair makes \(\mh=0\) for any such \(D\).
For example, on \(K_6\) with \(w_e=1/2\) one clamp permits this
cancellation, whereas \(\kw=2\) clamps guarantee zero magnetization
for \emph{every} choice.

At any \(\eta>0\) the lower bound in Theorem~\ref{thm:box} survives
every rule for breaking ties. Its residual ferromagnet has a unique
minimizer. Indeed the lattice inequality in Lemma~\ref{lem:plus}
and spin reversal give \(F_{J,0}(|m|)\le F_{J,0}(m)\).
The uniform positive field makes the comparison strict if any coordinate
is negative. Every minimizer thus has nonnegative magnetizations,
hence nonnegative messages by Lemma~\ref{lem:flux}. The fixed point
in that cone is unique by Section~\ref{sec:ferro}. Consequently the weak-field
threshold in Theorem~\ref{thm:main} is unchanged by tie breaking.
The witness still uses the freedom to disconnect \(D\) after the
set is chosen.

\section{Susceptibility and the critical window}\label{sec:response}

\subsection{Exact first-order coefficient}
Let \(U=V\setminus D\) and first assume \(R_D(w)<1\).
At every finite field the conditional minimizers are interior and
their reduced Hessians are positive definite. This follows from
\eqref{eq:scale}, \(|\gamma|\le w\), the absolute-value comparison in
Proposition~\ref{prop:fiber}, and Lemma~\ref{lem:radius}.
The solutions depend analytically on \(t,h\) in local neighborhoods
by the implicit function theorem. Uniqueness makes these branches
agree. The envelope derivative \(\nabla_h \Lambda_s=m^s\) includes the fixed
spins, and \(\chi^s=\nabla_h^2 \Lambda_s\) is the inverse reduced Hessian
on \(U\), extended by zero on \(D\).
Differentiating the mixture gives
\begin{equation}\label{eq:chi}
 \mh=\nabla_h\log\sum_s e^{\Lambda_s},\qquad
 \bh=\nabla_h\mh=\sum_s q_s\chi^s+\Cov_q(m^s).
\end{equation}
The second term accounts for changes in the assignment probabilities.

With \(\chi\) the exact spin covariance, define
\[
 \Delta(t)=\bh(0)-\chi(0),\qquad
 K_D(w)=\max_{|t|\le w}\|\Delta(t)\|_{\infty\to\infty}.
\]
The norm is the maximum absolute row sum. Both magnetizations are odd
in \(h\). Compactness of the parameter box gives a uniform cubic
remainder in \(\mh-m^{\rm ex}=\Delta(t)h+O_{G,w}(\|h\|_\infty^3)\).
Choosing the signs of \(h_i\) to match a maximizing row proves
\begin{equation}\label{eq:linear}
                  E_D(\eta;w)=\half\eta K_D(w)+O_{G,w}(\eta^3).
\end{equation}

\subsection{Worst diagonal error}
For residual sites let \(\ret_i\) denote the total weight of
nonempty returns to \(i\) on \(U\), as in \eqref{eq:self}. Set
\[
 N_{ij}=\sum_{\gamma:j\leadsto i} w(\gamma),\qquad \ret_i=N_{ii}-1,
\]
where the walks are nonbacktracking, weights multiply with repetitions,
and the empty walk has weight one. There is no restriction between the
last and first edges of a returning walk. Extend \(N,\ret_i\) by zero
on deleted sites. The series converges since \(R_D<1\).

\begin{theorem}\label{thm:diag}
On \(U\), \(N=A(w|_{G[U]})^{-1}\). For every \(i\),
\[
            \max_{|t|\le w}|\Delta_{ii}(t)|=\ret_i.
\]
All maxima are attained by the same interaction vector. For arbitrary
finite fields,
\[
   |\bh_{ii}-(1-\mh_i^2)|\le (1-\mh_i^2)\ret_i .
\]
\end{theorem}
\begin{proof}
At a slice solution write \(v_i^s=1-(m_i^s)^2\) and
\(d_e^s=\phi'_{t_e}(h_{\tail(e)}^s+(Sp^s)_e)\).
Then \(|d_e^s|\le w_e\). Differentiation of \eqref{eq:bp} gives
the absolutely convergent series
\begin{equation}\label{eq:walk}
       \chi^s_{ij}=v_i^s\sum_{\gamma:j\leadsto i}
                                  \prod_{e\in\gamma}d_e^s,\qquad i,j\in U .
\end{equation}
Indeed each step of the differentiated equation adds one directed
edge and excludes its immediate reverse. With \(t=w\) on the residual
graph, zero elsewhere, and \(h=0\), the slice messages vanish and
\(d_e^s=w_e\). Thus the series gives \(N\), which is the inverse
Hessian by \eqref{eq:scale}.

Let \(C_i^s\) be the sum of the nonempty return terms in
\eqref{eq:walk}, before multiplication by \(v_i^s\). Equation~\eqref{eq:chi}
gives
\[
 \bh_{ii}-(1-\mh_i^2)=\sum_s q_s v_i^s C_i^s .
\]
For \(i\in D\) take both factors on the right to be zero. Use
\(|C_i^s|\le \ret_i\) and \(\sum_s q_s v_i^s\le1-\mh_i^2\).
At zero field both magnetizations vanish, so the left side is
\(\Delta_{ii}\). The interaction vector used above attains equality
at all sites.
\end{proof}

A residual simple cycle \(C\) gives
\(\ret_i\ge 2w(C)/(1-w(C))\) for every \(i\in C\), by its two orientations
and all repetitions. Hence for \(R_D<1\) the first-order coefficient
vanishes exactly for a residual forest. Even a single cycle can have
arbitrarily large self-response error as its weights approach one.
For example, the disjoint union of \(K_4\) and \(b\) triangles, all
with weight \(1/2\), has \((\kw,\ks,\fb)=(0,1,2+b)\), where
\(\fb\) is the feedback vertex number of the positive-weight support.
After deleting one vertex in \(K_4\), each remaining triangle has
self-response error \(2/7\) in the worst case.

With \(\ret_*=\max_i\ret_i\), Proposition~\ref{prop:fullrow} gives
\(\ret_*\le K_D(w)\le C_G\ret_*\) for a constant depending only
on the graph. Thus controlling all returns also controls the full
response error, though the factor can be large. At high temperature
\eqref{eq:girth} gives more information. If the residual girth
is \(g<\infty\) and all bounds are scaled by \(\lambda\downarrow0\),
the worst diagonal and off-diagonal errors first occur at orders
\(\lambda^g\) and \(\lambda^{g+1}\), respectively.

\paragraph{Comparison with two simple predictions.}
Keep this fixed graph with \(g<\infty\). The independent-spin
prediction \(\tanh h_i\) has zero diagonal error. Its worst absolute
row sum is at least \(\lambda w_{ij}\) for any positive edge \(ij\).
Turn on just that edge with \(t_{ij}=\lambda w_{ij}\). The exact
cross-response is \(\lambda w_{ij}\), while the prediction has
none. The constant probability predictor has row error at least
one from the diagonal. Since \(K_D(\lambda w)=O(\lambda^g)\)
and \(g\ge3\), the mixture has smaller worst response error than
either prediction for sufficiently small \(\lambda>0\).
This comparison requires weak couplings. Weak fields alone do
not imply it.

\begin{prop}[Threshold for bounded slope]\label{prop:slope}
For fixed \(D\), the supremum of the absolute row norm of
\(\bh(0)-\chi(0)\) over \(|t|\le w\) satisfying \(R_D(|t|)<1\)
is finite if and only if \(R_D(w)<1\). It vanishes precisely for
a residual forest.
\end{prop}
\begin{proof}
For a strictly subcritical box, finiteness follows from compactness
and the analytic dependence above. Theorem~\ref{thm:diag} detects
every remaining cycle. Forests are exact by Theorem~\ref{thm:box}.
Suppose \(R_D(w)\ge1\). Set the residual couplings
to \(t=uw\) with \(u\uparrow1/R_D\) and the other couplings to zero.
The least eigenvalue of the residual \(A(uw)\) tends to zero by
Lemma~\ref{lem:radius}. Its inverse has divergent trace, hence
unbounded maximum diagonal. No derivative at a singular solution is
needed. The minimum clamp count for uniformly bounded response error
is therefore \(\ks\), and that for exact response is \(\fb\).
\end{proof}

We use \(K_D=+\infty\) for the supremum in
Proposition~\ref{prop:slope} when \(R_D(w)\ge1\).

\paragraph{A test at a prescribed tolerance.}
By Theorem~\ref{thm:diag} and the divergent diagonal in
Proposition~\ref{prop:slope}, the worst self-response error is
\(\ret_*\) for \(R_D(w)<1\) and infinite otherwise.
This proves \eqref{eq:self}. In particular
\[
 \ks\le\self(\delta)\le
       \min\{|D|:K_D(w)\le\delta\}\le\fb .
\]
Both middle quantities equal \(\fb\) at zero tolerance and \(\ks\)
at all sufficiently large finite tolerances. The triangle example
above gives \(\self(\delta)=1\) for \(\delta\ge2/7\) and \(2+b\)
otherwise.

There is a test for a proposed set \(D\) that uses only vertex
matrices. Write \(A_U=A(w|_{G[U]})\). For nonempty \(U\), the
self-response tolerance is met precisely when
\[
        A_U-(1+\delta)^{-1}e_i e_i^\top\succeq0
               \qquad(i\in U),
\]
where \(e_i\) denotes a coordinate vector. Averaging these inequalities
forces \(A_U\succ0\), hence \(R_D(w)<1\). For positive definite
\(A_U\), conjugation by \(A_U^{-1/2}\) makes the tests equivalent
to \((A_U^{-1})_{ii}\le1+\delta\) for every \(i\), as required.
The empty residual graph meets every tolerance.

\subsection{The residue of the response error}
We now shrink the entire box to \(uw\), \(0<u<1\), approaching an
endpoint where \(R_D(w)=1\). All \(O\)-constants in this section
may depend on the fixed graph and the endpoint weights. Write
\(\|\cdot\|_{\rm row}=\|\cdot\|_{\infty\to\infty}\).
For any subcritical box put \(B_D=\|N\|_{\rm row}\). Then
\begin{equation}\label{eq:rows}
 B_D-n\le\max_{|t|\le w}\|\Delta(t)\one\|_\infty
      \le K_D(w)\le B_D+2n .
\end{equation}
Indeed, \eqref{eq:chi} and \eqref{eq:walk} bound the entries of
\(\bh\) by \(N_{ij}+1\) in absolute value. Exact covariance entries
have magnitude at most one. For the lower bound use the absolute
upper residual interactions and disconnect \(D\), as in
Theorem~\ref{thm:diag}. A maximizing residual row then has estimated
row sum \(B_D\). If the residual graph is empty the lower bound is
automatic.

For each component \(H\) of residual radius one put \(A_H(u)=A(uw_H)\)
and take a positive null vector \(x_H\) of \(A_H(1)\).
With each summand extended by zeros, we have
\begin{equation}\label{eq:residue}
 P_D=\sum_H\frac{x_H x_H^\top}{-x_H^\top A_H'(1)x_H},
 \qquad N(uw)=\frac{P_D}{1-u}+O(1).
\end{equation}
To verify the expansion, write \(x=x_H\). The linear messages of
Lemma~\ref{lem:radius} with \(\xi=x,h=0\) are nonnegative and strictly
positive in both directions on the core. Differentiating gives
\[
 -x^\top A'_H(1)x=2\sum_{ij\in E(H)}
      \frac{w_{ij}(x_i-w_{ij}x_j)(x_j-w_{ij}x_i)}{(1-w_{ij}^2)^2}>0.
\]
Each factor in parentheses has the sign of the corresponding
message. In the splitting into the kernel and its orthogonal
complement the complementary block is invertible, and the mixed
block is \(O(1-u)\). Inverting the scalar Schur complement gives
\eqref{eq:residue}. The remaining components stay nonsingular.

Consequently both \(K_D(uw)\) and the worst site response error
to a uniform field have leading term
\(\|P_D\|_{\rm row}/(1-u)\). In particular with
\(K^*_r=\min_{|D|\le r} K_D\),
\[
 K^*_r(uw)=
 \begin{cases}
 +\infty\text{ for all }u\text{ sufficiently near }1,&r<\kw,\\
 \displaystyle\frac{\min_{|D|\le r,\ R_D(w)=1}\|P_D\|_{\rm row}}{1-u}
       +O(1),&\kw\le r<\ks,\\
 O(1),&r\ge\ks .
 \end{cases}
\]
Here we used \(R_D(uw)=uR_D(w)\) and finiteness of the candidate
family. This argument differentiates first, and does not make the
remainder in \eqref{eq:linear} uniform at criticality.

\subsection{Simultaneous approach to criticality}
Fix \(R_D(w)=1\). On each critical component \(H\) put
\(\B_H=\diag(w|_H)S_H\), and choose nonnegative right and left Perron vectors
\(y,l\) satisfying
\[
 \B_H y=y,\qquad l^\top \B_H=l^\top,\qquad
 \max_i\sum_{e:\head(e)=i}y_e=1,\qquad l^\top y=1 .
\]
The core argument in Section~\ref{sec:bethe} shows that eigenvalue one
is algebraically simple on the component. The non-core diagonal
blocks are nilpotent, so they add no copy of this eigenvalue, and
the core Perron root is simple even if the core is periodic.
In the component calculation \(S\) denotes \(S_H\).
Set
\begin{equation}\label{eq:cubic}
 \beta_H=\sum_e l_e w_e,\quad
 \alpha_H=\frac13\sum_e l_e w_e(1-w_e^2)(Sy)_e^3,\quad
 (1-u)z_H+\alpha_H z_H^3=\beta_H\eta ,
\end{equation}
where \(z_H\) is the positive root. Both coefficients are positive
by the core contributions.

\begin{theorem}[Crossover of the worst error]\label{thm:critical}
Fix \(G,D,w\) with \(R_D(w)=1\). For \(0<u\le1\), along every joint limit \(u\to1\), \(\eta\downarrow0\)
with \(\eta>0\),
\begin{equation}\label{eq:critical}
                  2E_D(\eta;uw)\sim\max_H z_H .
\end{equation}
The interaction vector equal to \(uw\) on the residual edges and
zero elsewhere, with uniform field \(\eta\), attains the leading term.
\end{theorem}
\begin{proof}
We reduce to one scalar equation per critical component and
then compare its scale with the width in Theorem~\ref{thm:box}.

\smallskip\noindent\emph{Step 1. Complementary directions.}
Consider the greatest ferromagnetic sent fields \(p\) on \(H\).
They tend to zero, since they remain bounded and at the limiting
parameters zero is the only nonnegative solution. Put
\(\eps=1-u\), \(a=l^\top p\), \(p=ay+v\), \(l^\top v=0\).
The Taylor expansion of \eqref{eq:T} is
\[
 (I-u\B_H)p=u w\eta-
 \left(\frac{u w_e(1-u^2w_e^2)}3(\eta+(Sp)_e)^3\right)_e
 +O((\eta+\|p\|)^5),
\]
where \(w\) on the right is the vector of directed weights.
The subspace \(l^\perp\) is invariant under \(\B_H\), and
\(I-u\B_H\) has a uniformly bounded inverse there for \(u\) near
one by simplicity and continuity. Applying \(I-yl^\top\)
gives \(\|v\|\le C(\eta+a^3+\|v\|^3)\) and hence
\(\|v\|=O(\eta+a^3)\).

\smallskip\noindent\emph{Step 2. The Perron coordinate.}
Project by \(l^\top\). Replacing the
argument of the cubic by \(aSy\) costs
\(O((\eta+a^3)(\eta+a)^2)\), and replacing its coefficient by
its endpoint value costs \(O(\eps a^3)\). Thus
\[
             \eps a+\alpha_H a^3=\beta_H\eta+o(\eta+a^3).
\]
Absorb the cubic part of the error to get \(a^3=O(\eta)\).
The right side is now \((1+o(1))\beta_H\eta\). On the positive
half-line, multiplying the argument of the polynomial by \(c\ge1\)
multiplies its value by at least \(c\). Hence \(a/z_H\to1\).

\smallskip\noindent\emph{Step 3. From a fixed point to worst error.}
We have \(\eta/z_H=(\eps+\alpha_H z_H^2)/\beta_H\to0\).
Thus \(\|v\|=O(\eta)=o(z_H)\). The chosen normalization of
\(y\) and \(\tanh x=x+O(x^3)\) give maximum magnetization
\((1+o(1))z_H\). Subcritical components contribute \(O(\eta)\)
by the implicit function theorem. The \(O(n\eta)\) terms in
Theorem~\ref{thm:box} are negligible relative to \(\max_H z_H\),
including in the lower-bound construction.
\end{proof}

For \(\eta=o(\eps^{3/2})\) the root is asymptotic to
\(\beta_H\eta/\eps\). In the opposite range \(\eps=o(\eta^{2/3})\)
it is asymptotic to \((\beta_H\eta/\alpha_H)^{1/3}\). At the
transition, \(z_H/\sqrt\eps\) solves the cubic with linear coefficient
one and right side \(\beta_H\eta/\eps^{3/2}\).
For \(\eps>0\), the rescaling
\(x=\sqrt{\alpha_H/\eps}\,z_H\) gives
\(x+x^3=\sqrt{\alpha_H}\,\beta_H\eta/\eps^{3/2}\).
Both terms contribute on the scale \(\eta\asymp\eps^{3/2}\).

The transfer to worst probability error in \eqref{eq:critical}
uses the variation of the assignment weights and comparison to
the exact finite system. The cubic equation itself has precedents.

The two ways of computing the linear coefficient agree. The uniform-field derivative of the
messages at zero is
\((I-u\B_H)^{-1}uw=y\beta_H/(1-u)+O(1)\), so its maximum site response
has residue \(\beta_H\) as in \eqref{eq:residue}.
For \(K_4\) at \(w=1/2\), \(y_e=1/3\), \(l_e=1/4\), and
\((\beta_H,\alpha_H)=(3/2,1/9)\). For uniform critical edge weight \(\tau\), \(Sy=y/\tau\)
gives \(\alpha_H=(1-\tau^2)\sum_e l_e y_e^3/(3\tau^2)\) and
\(\beta_H=\tau\sum_e l_e\). When \(H\) is its own 2-core these
are the coefficients of \cite[\S4.3, Eq.~(4.2)]{rigidity} with
\(\mu=u-1\) and our normalization of \(y\). If trees are attached,
incoming arcs from the trees can contribute to \(\beta_H\). On a regular graph the homogeneous equation also follows
from Baxter's recursion~\cite[\S4.8]{baxter}.

\subsection{Passing from one set to a budget}
\begin{proof}[Proof of Theorem~\ref{thm:budget}]
The susceptibility assertions follow from Theorem~\ref{thm:diag}
and Proposition~\ref{prop:slope}, as shown in the tolerance test above.
For the probability error, first fix a set \(D\). If \(R_D(w)>1\),
choose \(u_0<1\) with \(R_D(u_0w)>1\). The positive zero-field error
on this smaller box bounds the error from below for all \(u\ge u_0\)
and \(\eta>0\), by inclusion of the input sets. Probability error is
at most one.

When \(R_D(w)=1\), each positive root in \eqref{eq:cubic} is
bounded above by the smaller of \(\beta_H\eta/(1-u)\) and
\((\beta_H\eta/\alpha_H)^{1/3}\). One term on the left of that
equation is at least half the right side, giving the matching lower
order. Apply Theorem~\ref{thm:critical}.

For \(R_D(w)<1\) with a cycle, use \eqref{eq:linear} on the full
box for the upper bound and on the fixed smaller box \(w/2\) for
the lower bound. Theorem~\ref{thm:diag} gives a positive coefficient
on the smaller box. The forest assertion follows from
Theorem~\ref{thm:box} and these three nonzero lower bounds.

There are only finitely many sets. The critical order tends to zero
and its ratio to \(\eta\) tends to infinity in every joint limit.
The least available order at each budget is therefore exactly
\eqref{eq:budgets}, including when thresholds coincide.
\end{proof}

\section{Choosing a clamped set}\label{sec:select}

On 32 regular graphs with 14 vertices, every single clamp left a worst probability error above \(0.179\). On the same interaction boxes a
shortlist search for two spins brought it below \(0.002302\) on
every graph. The second clamp crossed the threshold in
Theorem~\ref{thm:main}. At a fixed budget the ranking problem is
more delicate. Figure~\ref{fig:sep} certifies that the smallest
radius can miss the smallest error. With the weights recalibrated
near criticality for two clamps, screening excluded the optimal pair
on 27 of 48 graphs and did worse on average than sequential weighted
collective influence (CI).

\subsection{An additive guarantee and a test for optimality}
At a given budget \(r\), assign score \(S_D=0\) to a forest and
\(S_D=M_D\) otherwise. Denote the bounds on \(E_D\) from
Theorem~\ref{thm:box} by \(L_D,U_D\), both taken as zero on forests.
For equal cardinalities, minimizing \(S_D\) minimizes this upper
bound. The following distinction matters at positive fields.

\begin{cor}\label{cor:choice}
If \(|A|=r\) and \(S_A\le\min_{|D|=r}S_D+\delta\), then
\[
  0\le E_A-\min_{|D|=r}E_D
        \le b_n+\half b_{n-r}+\half\delta .
\]
If \(U_A<L_D\) for every competitor, \(A\) is the unique minimizer
of the true worst-case error.
\end{cor}
\begin{proof}
For a true minimizer \(D_*\), subtract \(2E_{D_*}\ge S_{D_*}-b_{n-r}\)
from \(2E_A\le S_A+2b_n\). The second assertion is strict interval
separation.
\end{proof}

For positive \(\eta\), iterate \eqref{eq:T} from zero and from the
upper vector, squeezing \(M_D\) by monotonicity and uniqueness.
Stop when a candidate's score upper bound is within \(\delta>0\)
of the smallest score lower bound. One can drop candidates whose
lower bound exceeds the best upper bound. At zero field, the lower
iteration can remain at an unstable zero solution. The radius
criterion detects whether the maximal solution is nonzero.
We use positive field for numerical ranking. For rational \(w\),
the sign test for \(A(w)\) in Lemma~\ref{lem:radius} can also be
performed by rational symmetric elimination.

The additive estimate is informative when the score differences
dominate the field correction. In the strictly subcritical regime
the correction can itself be of the same order as the score.
Appendix~\ref{app:sharp} gives a tighter bound on the change in
the weights and the exact magnetization, using one positive vector
on the undeleted graph for all candidates.

\subsection{Screening by the nonbacktracking radius}
For a simple positive Perron eigenvalue \(\rho\) of \(\B_w\)
take a right vector \(y\). A left vector is \(l_e=y_{\bar e}/w_e\),
as one checks by reversing the permitted transitions. Here \(w_e>0\)
on the retained support.
If incident weights at \(i\) are multiplied in both directions by
\(e^\theta\), then
\begin{equation}\label{eq:sensitivity}
 g_i=\sum_{j\sim i}\frac{y_{i\to j}y_{j\to i}}{w_{ij}},
 \qquad \left.\frac{d\rho}{d\theta}\right|_0
       =\frac{2\rho}{l^\top y}g_i .
\end{equation}
Indeed differentiating scales precisely the affected rows of
\(\B_w\), giving \(l^\top\B_w' y/(l^\top y)\).
Edge sensitivity for the nonbacktracking radius is also used
in~\cite{nbdec}. At uniform
weights this ranking is CI Propagation as in the published
equation~(12) of Morone et al.~\cite{ci}. The derivative describes
an infinitesimal change. Deleting a vertex is a finite change.

We call the ranking by \(g_i\) weighted CI. The rule selecting
one vertex at a time recomputes it after deletion.
Our shortlist takes the four highest initial \(g_i\) and the \(r\)
vertices proposed by sequential Mpower~\cite{wj}, a return-walk
score. It removes duplicates and compares \(S_D\) on every \(r\)-subset of this pool.
For tied scores we prefer the lower vertex index. If the positive
Perron root is absent or multiple, one can fall back to all candidates
without invoking the derivative. The timed implementation uses the
numerical power iteration specified in Appendix~\ref{app:example}. For
\(r=1,2\) the pool has at most five or six vertices respectively.
This is a heuristic restriction of the search. We also minimize
the residual radius on the same pool to isolate the effect
of scoring the magnetization. The error interval of a returned set
remains valid whether or not the pool contains an optimum.

\subsection{One clamp versus two at the same edge bounds}\label{sec:matched}

We used 48 graphs on 14 vertices, 16 per family. For each graph we
set the undeleted radius near \(1+2/14\) and \(\tanh\eta=10^{-4}\).
We kept every edge bound and the field bound unchanged when moving
from one clamp to two. Write \(D_r\) for the set returned by the
magnetization shortlist at budget \(r\). The two searches choose
their sets separately.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lccc@{}}
\toprule
Graph family & \(\kw=\ks\) & Mean \(E_{D_1}\) & Mean \(E_{D_2}\)\\
\midrule
3-regular & 2 & \([.23158,.23332]\) & \([.00013,.00214]\)\\
4-regular & 2 & \([.21732,.21907]\) & \([.00021,.00222]\)\\
Cycle with 14 chords & 1 & \([.00092,.00294]\) & \([0,.00167]\)\\
\bottomrule
\end{tabular}
\caption{One and two clamps on the same boxes. The threshold holds
for every graph in the row. The intervals enclose the mean of the
16 graph-specific worst probability errors, using
Theorem~\ref{thm:box} with outward rounding.}\label{tab:matched}
\end{table}

On each regular graph the conclusion is stronger than the difference
of means in Table~\ref{tab:matched}. All \(32\cdot14=448\) single
deletions left \(R_{\{i\}}>1\), while every selected pair had
\(R_{D_2}<1\). On each graph the bounds certify
\[
            \min_{i\in V} E_{\{i\}}>0.179,\qquad
            E_{D_2}<0.002302 .
\]
Thus no choice of a single vertex could match the selected pair.
On the cycles with added chords the shortlist already brought the
radius below one with a single clamp. The mean error intervals
there overlap.

Only two of the 32 regular graphs had \(D_1\subset D_2\).
To check whether the gain required replacing the first vertex,
we also examined all 13 ways to extend each singleton.
For each of the 448 starting choices \(i\), the extension
\(\{i,j\}\) minimizing \(S_{\{i,j\}}\) had \(E_{\{i,j\}}<0.002632\).
The choice of partner mattered. Among the \(32\binom{14}{2}\)
pairs, 151 had certified error above \(0.1\).
Section~\ref{sec:timing} gives the checks.

\subsection{A certified separation on fourteen vertices}\label{sec:example}
Consider the cubic graph in Appendix~\ref{app:example}, with edge
bounds given there and \(\tanh\eta=10^{-4}\). For one deletion,
vertex 12 uniquely minimizes the radius. As shown in
Figure~\ref{fig:sep}, the comparison reverses for the probability
error,
\[
     E_{\{12\}}\ \ge 0.279311 > 0.275687\ \ge E_{\{10\}}.
\]
Vertex 10 is certified uniquely optimal against all thirteen
competitors. Both residual graphs are supercritical. Weighted CI ranks \(1,3,12,5\)
first, in that order, and Mpower proposes \(1\). The pool
\(\{1,3,5,12\}\) therefore excludes \(10\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.06cm,y=0.77cm,font=\small]
\draw[->] (0,0)--(10.25,0);
\draw[->] (0,0)--(0,6.05);
\foreach \x/\lab in {1/1.029,3/1.030,5/1.031,7/1.032,9/1.033}{
 \draw (\x,0)--(\x,-.10) node[below]{\lab};}
\foreach \y/\lab in {1/.275,2/.280,3/.285,4/.290,5/.295}{
 \draw[black!13] (0,\y)--(10,\y);
 \draw (0,\y)--(-.08,\y) node[left]{\lab};}
\node[rotate=90] at (-1.43,3) {Probability error \(E_D\)};
\node at (5,-1.13) {Residual radius \(R_D\)};
\foreach \x/\lo/\hi/\lab in {6.044/.280371/.282028/2,8.464/.292264/.293905/8}{
 \draw[black!65,thick] (\x,{200*(\lo-.270)})--(\x,{200*(\hi-.270)})
  node[right,black]{\lab};
 \fill[black!65] (\x,{100*(\lo+\hi-.540)}) circle (1.5pt);}
\draw[ink,very thick] (4.582,.804)--(4.582,1.1374)
 node[right,fill=white,inner sep=1.2pt]{10, least error};
\fill[ink] (4.582,.9707) circle (2pt);
\draw[orange!64!black,very thick] (1.495,1.8622)--(1.495,2.194)
 node[above right,fill=white,inner sep=1.2pt]{12, least radius};
\fill[orange!64!black] (1.495,2.0281) circle (2pt);
\end{tikzpicture}
\caption{The four smallest residual radii, labeled by the deleted
vertex. Vertical segments are certified outer intervals. Horizontal
uncertainty is smaller than the marker width. Appendix~\ref{app:example}
reports all fourteen intervals.}\label{fig:sep}
\end{figure}

\subsection{What the comparisons measure}
With one clamp the shortlist reduced the mean worst error relative
to weighted CI on the 48 graphs in Table~\ref{tab:matched}.
Even so, the 48-graph mean was at least \(0.149\) for every method
in Table~\ref{tab:main}. On the same boxes the constant probability
\(1/2\) has worst error at most
\[
             \tfrac12\tanh(14\atanh(10^{-4}))<0.0007,
\]
by the exact spin-reversal bound in Section~\ref{sec:error}.
Even the smallest mean is over 200 times this bound. These tests
measure how much spurious magnetization remains with one clamp.
The two-clamp bounds in Table~\ref{tab:matched} also leave the
comparison with the constant predictor unresolved.

Holding the shortlist fixed, radius and magnetization selected
the same vertex in 44 of 48 cases. The paired error bounds do
not establish a mean improvement from magnetization scoring, which
took about four times as long. After recalibration for two clamps in
Table~\ref{tab:two}, the scores agreed on all 48 restricted pools.
Screening the vertices eliminated the best pair on 27 graphs.

Appendix~\ref{app:example} reports the certified intervals, timing
comparisons and a separate test on twelve realized inputs per
graph. None of those inputs disconnects the clamped vertex.
On that test upper-model pseudo-greedy had smaller average site
and log partition errors than the magnetization shortlist.

\section{Discussion}\label{sec:discussion}

The first clamp budget eliminates competing optima in every
conditional problem. The second keeps the response error bounded.
For the estimator \eqref{eq:risk} they exclude poles of
\(\det(I-v\B_w(G-D))^{-1}\) on \(0<v<1\) and \(0<v\le1\),
respectively, by Perron--Frobenius. Exactness requires breaking
every cycle. On \(K_{25k}\) in \eqref{eq:opening} the move from
\(k\) to \(k+1\) doubles the number of slices. Going from \(k+1\)
to exact inference by this procedure multiplies it by \(2^{24k-3}\).

For a fixed budget, first test whether the residual radius can
be brought below one. Above one, the worst choice of minimizers
already gives positive error at zero field. At one, use the cubic in \eqref{eq:cubic} to estimate the leading
error. Below one, test \eqref{eq:self} for a desired accuracy of
self-response. A forest gives exact inference. Far below threshold
the uncertainty in the magnetization bound can hide the entire
error. Estimating the full row norm in \eqref{eq:linear} at the cost
of a ferromagnetic message pass would be more informative there.

Two related results concern different choices of what to control.
Allowing arbitrarily strong interactions turns separation dimension
into the deletion number to a pseudoforest. Its ratio to the maximum
negative index can grow as \(\log n\) (Appendix~\ref{app:unrestricted}).
In the subcritical regime the residual log zeta function also bounds
the log partition error and the change in assignment log odds
(Appendix~\ref{app:cycles}).

Two assumptions are essential to the proofs. The interaction box
allows each coupling to pass through zero. The dimension argument
uses continuous sign changes, and the error witness disconnects
the clamped sites. Also, we use global conditional optima. A
converged BP solution on a supercritical slice may be suboptimal.
A guarantee for such an implementation would need to include its
optimization error.

The two pair comparisons illustrate different decisions. At the
original edge bounds, one more clamp sufficed on all 32 regular
graphs, even with the first site retained. At the recalibrated
bounds, ranking vertices individually discarded optimal pairs.
Both decisions used only the bounds, so the sets can be reused
as the fields vary. The value of observing the couplings or choosing
the second site after the first assignment remains open.

\clearpage
\appendix
\section{Regular graphs with one unstable direction}\label{app:regular}

\begin{proof}[Proof of Theorem~\ref{thm:one}]
We first bound mixtures, then identify the stationary points in the
sphere construction, and finally treat prescribed signs. Let the graph be \(d\)-regular, with combinatorial
Laplacian \(L\) of gap \(\lambda>0\), and suppose \(|t_e|\le T<1\).
Use the constants
\[
 \alpha=\frac{T}{1+T},\qquad c_*=1-\frac{8}{\pi^2},\qquad
 e_T=\frac{T(1-T)}{8(1+T)^3}.
\]

\par\medskip\noindent\textbf{Step 1. Mixtures of Hessians.}
For an edge write \(q=|\gamma_{ij}|\), \(a=q/(1+q)\) and
\(\sigma=\sgn t_{ij}\), choosing either sign at zero. Its term
in \eqref{eq:A} is
\[
 -a(x_i^2+x_j^2)+\frac{q}{1-q^2}(x_i-\sigma x_j)^2
 \ \ge\ -\alpha(x_i^2+x_j^2)+\alpha(|x_i|-|x_j|)^2.
\]
Indeed the left side is at least \(-2a|x_ix_j|\).
Consider a probability average of reduced Hessians at arbitrary
interior magnetizations and admissible interactions. Set
\(z_i=\delta m_i\sqrt{\mathbb E[(1-m_i^2)^{-1}]}\), assuming finite
averages. By the reverse triangle inequality in \(L^2\), the averaged
form is at least
\begin{equation}\label{eq:plane}
               (1-d\alpha)\|z\|_2^2+\alpha L[|z|].
\end{equation}
For a full Hessian at an edge optimum, each variation has cost
at least that of its projection onto the magnetizations by the
Schur complement. Pure edge variations have strictly positive cost.
Thus any plane on which the full average is nonpositive projects
injectively to a plane of \(z\)'s satisfying the same inequality.

On every plane there is a unit vector \(z\) with
\(\|z\|_1\le\sqrt{8n}/\pi\). For an orthonormal basis \(u,v\), average
\(\|u\cos\theta+v\sin\theta\|_1\) around the circle to get
\((2/\pi)\sum_i\sqrt{u_i^2+v_i^2}\le\sqrt{8n}/\pi\).
For this vector \(L[|z|]\ge\lambda(1-\|z\|_1^2/n)\ge c_*\lambda\).
Hence all these averages have at most one nonpositive eigenvalue if
\begin{equation}\label{eq:gap}
                  1-d\alpha+\alpha c_*\lambda>0.
\end{equation}
Rescaling proves the assertion for nonzero positive combinations.

\par\medskip\noindent\textbf{Step 2. Stationary points on the sphere.}
Assume \eqref{eq:gap} and take any member of Lemma~\ref{lem:sphere}.
Flip spins so the interactions are nonnegative. At zero magnetization
the Hessian has a negative eigenvalue, since some component has
radius greater than one. All remaining eigenvalues are strictly
positive. There is a single supercritical component, and every other
component is strictly subcritical.

If \(m\ne0\) is stationary then
\[
 Qm=0,\qquad Q=\int_0^1 D^2 F_{J,0}(s m)\,ds .
\]
The preceding bound implies \(Q\succeq0\) with one-dimensional
kernel. Its off-diagonal entries are strictly negative on the positive
edges. The kernel vector is therefore supported on one component,
where it is strictly of one sign by Perron--Frobenius. This must be
the supercritical component by Proposition~\ref{prop:fiber}. The
argument of Lemma~\ref{lem:plus} gives exactly one such solution
up to reversal. Both are global minima.

At the positive solution the derivative \(C\) of the message update
restricted to that core satisfies \(Cp<p\) on its strictly positive
fixed vector, by strict concavity. Thus \(\rho(C)<1\). The other
components have radius less than one at zero and the tree blocks
are nilpotent. By the similarity following \eqref{eq:corr} and
Lemma~\ref{lem:radius}, the Hessian at the minimum is positive definite.
Reversal gives the same at the other minimum, completing the count.

\par\medskip\noindent\textbf{Step 3. A common statistic for prescribed signs.}
Fix signs \(\sigma_{ij}\) independently of the magnitudes, and put
\(L_\sigma[x]=\sum_{ij}(x_i-\sigma_{ij}x_j)^2\).
Since \(L_\sigma[x]\ge L[|x|]\), the same plane argument and the
min--max principle give \(\lambda_2(L_\sigma)\ge c_*\lambda\).
Let \(v\) be a unit bottom eigenvector of \(L_\sigma\).

In \eqref{eq:corr} each square root is bounded above by
\(1-(1-t^2)u^2/2\) or its counterpart. The roots increase with
\(|t|\), and the product is at most their average. Also
\(|m_i|\le |u|+T|v'|\), where \(v'\) denotes the second cavity
magnetization in that formula, by the addition formula for \(\tanh\). Consequently
\[
 T-q\ge\frac{T(1-T^2)}4(u^2+{v'}^2)
       \ge\frac{T(1-T)}{4(1+T)}(m_i^2+m_j^2),
 \qquad \frac{\alpha-a}2\ge e_T(m_i^2+m_j^2).
\]
In each edge term keep half the slack \((\alpha-a)(x_i^2+x_j^2)\)
for this last bound. The rest, together with the squared difference,
contributes at least \(\alpha(x_i-\sigma_{ij}x_j)^2/4\). Summing gives
\[
 A(\gamma)[x]\ge (1-d\alpha)\|x\|_2^2+
          \frac\alpha4 L_\sigma[x]+d e_T\sum_i m_i^2x_i^2 .
\]
On \(v^\top\delta m=0\), Cauchy--Schwarz yields
\((v^\top x)^2\le\|x-\delta m\|_2^2\le\sum_i m_i^2x_i^2\).
It follows that every fiber of \(v^\top m\) is strictly convex in
the open cube when
\begin{equation}\label{eq:sign}
       1-d\alpha+\min\{\alpha c_*\lambda/4,d e_T\}>0.
\end{equation}
This suffices to distinguish all interior stationary points.

For \eqref{eq:opening}, \(d=25k-1\), \(\lambda=25k\),
\(d\alpha-1=k\alpha\), whereas \(c_*\lambda/4>k\) and
\(d(1-T)/(8(1+T)^2)>k\). Both tests hold. The sphere in
Section~\ref{sec:dim} thus lies entirely within the three-stationary-point
family, giving the lower bound \(k\) by the antipodal argument.
Projection onto \(k\) coordinates gives the upper bound.
The supercritical component supplies an index-one saddle, so
the index bound is attained. This proves Theorem~\ref{thm:one} and the example in
Theorem~\ref{thm:main}.
\end{proof}

\subsection{Sparse examples and an extensive barrier}
Throughout this subsection take the full uniform box \(w_e=T\)
on every edge of the connected \(d\)-regular graph. Suppose
\(d\alpha>1\) and \eqref{eq:sign} holds. After \(q\)
deletions at least \(dn/2-dq\) edges remain. Testing the residual
\(A(T)\) on the constant vector gives a necessary condition for
positive semidefiniteness,
\[
 0\le n-q-2\alpha(dn/2-dq),\qquad
 \kw\ge\left\lceil\frac{d\alpha-1}{2d\alpha-1}n\right\rceil .
\]
At \(d=3,T=.501,\lambda\ge .15\), one has \(d\alpha-1=2/1501\)
and \eqref{eq:sign} holds. This gives the stated bound
\(\lceil 2n/1505\rceil\) since \(3-2\sqrt2>.15\) permits such
a gap on arbitrarily large cubic graphs~\cite[Theorem 1]{bordenave}.

For fixed \(d,T\), choose \(0<\theta<(d\alpha-1)/(2d\alpha-1)\)
and use \eqref{eq:sphere} with \(k=\lfloor\theta n\rfloor+1\).
Set \(X_i=g_i^2\), \(s=\sum_i(1-X_i)\le\theta n\).
Along the direction \(g\) at zero, the magnitude of the negative
edge contribution with \(t_{ij}=Tg_ig_j\) equals
\[
 X_iX_j\,\frac{2T-T^2(X_i+X_j)}{1-T^2 X_iX_j}
 \ge 2\alpha X_iX_j .
\]
The fraction decreases in either argument. Since
\(\sum_{ij}X_iX_j\ge dn/2-ds\), we get \(A(t)[g]\le-\delta n\)
with \(\delta=d\alpha-1-(2d\alpha-1)\theta>0\).
Use the affine trial path \(m=\xi g,\ c_{ij}=t_{ij}\) in
\eqref{eq:F}. Its energy is even, and the mixed Hessian block at
zero vanishes by spin reversal. Hence its second derivative there
is \(A(t)[g]\). For \(|\xi|\le(1-T)/4\) every edge cell is at
least \((1-T)/8\), so the fourth derivative is bounded by \(C(d,T)n\).
Choosing a small fixed \(\xi>0\) gives
\[
 F_{J,0}(0)-F_{J,0}(m_*)\ge \delta\xi^2 n/4
\]
at either minimum \(\pm m_*\). Every path between them crosses the
zero fiber of the fixed-sign statistic for this model. Its minimum
is \(F_{J,0}(0)\) by convexity and stationarity, proving the barrier.

Finally, integrate \eqref{eq:plane} on the segment from zero to
\(m_*\). Dropping the Laplacian and using
\(\int_0^1(1-s)/(1-s^2)\,ds=\log 2\) gives
\[
 F_{J,0}(0)-F_{J,0}(m_*)\le(d\alpha-1)(\log 2)\|m_*\|_2^2.
\]
The antipodal argument therefore forces a strictly positive lower
bound independent of \(n\) on worst mean squared reconstruction error
per vertex for any statistic of dimension at most \(\theta n\),
even with the model available to the decoder.

\section{The gap when interactions are unrestricted}\label{app:unrestricted}

If all finite interaction strengths are allowed, the invariant has a
simple combinatorial limit. A component with at most one cycle has
radius below one at every strictly subunit weight. A component with
at least two independent cycles has an irreducible branched core
whose unweighted radius exceeds one, by its row sums. Since there
are finitely many induced subgraphs, a single constant weight sufficiently
near one exposes all such components. Applying the sphere lower bound on this
single box and the projection upper bound for every finite model
shows that the unrestricted separation dimension is the minimum number of vertex deletions to
a pseudoforest.

On the full binary local polytope let \(\iota\) be the maximum
negative index of an interior Bethe Hessian, \(\iota_{\rm mix}\)
the maximum for a nonzero positive linear combination of such
Hessians, and \(d_{\rm lin}\) the least rank of a linear map of
all tables on whose fibers the free energy is convex. The energy
term is affine, so these definitions do not require a choice of
model. Let \(k\) be the deletion number to a pseudoforest, and
\(p\) the maximum number of vertex-disjoint connected subgraphs
with more edges than vertices.

\begin{limitthm}
On finite simple graphs with all finite interactions allowed,
\[
 p\le\iota=\iota_{\rm mix}\le d_{\rm lin}=\sep=k
                    \le C p\log(p+1)
\]
for an absolute constant \(C\). The largest possible ratio
\(\sep/\iota\) on \(n\)-vertex graphs with \(\iota>0\) has order
\(\log n\).
\end{limitthm}

\subsection{Mixtures and projections}
\begin{proof}[Proof of the index and rank bounds]
At a single positive belief, eliminating the edge variations by a
Schur complement gives \eqref{eq:scale} with its own Pearson
correlations. This statement holds at any belief, since the affine
edge energy can be chosen to make its edge coordinates optimal.
For a mixture of full Hessians rescale the singleton variations so
the combined singleton Fisher form is \(\sum_i x_i^2\). Eliminate
the remaining edge directions \emph{after} forming the mixture.
For an edge let \(B_e[x_i,x_j]\) be its minimized mixed Fisher
form at the given endpoint variations. It is positive definite
and at least \(x_i^2\) and \(x_j^2\) separately by marginalization.
Thus the two diagonal entries of \(B_e^{-1}\) are at most one,
by further minimizing over the other coordinate. With
\(z_e=(B_e^{-1})_{12}\),
\[
       B_e^{-1}\preceq
       \begin{pmatrix}1&z_e\\z_e&1\end{pmatrix},
                  \qquad |z_e|<1 .
\]
Inverting and subtracting the duplicate singleton terms bounds the
reduced mixture below by \(A(z)\). This matrix is realized at one
belief with uniform singletons and
\(b_{ij}(x,y)=(1+z_{ij}xy)/4\). Pure edge directions cost strictly
positive energy, proving \(\iota_{\rm mix}=\iota\).

Every convexifying linear map gives a subspace on which all these
forms are nonnegative. Retaining \(k\) vertex means works, since
the form restricted to their kernel is nonnegative by the argument
of Proposition~\ref{prop:fiber} applied to the correlations of the
belief. The Schur complement lifts this to all table variations.
For the reverse inequality, apply the family in
Lemma~\ref{lem:sphere} to the common weight sufficiently near one
described above. If a map of rank less than \(k\)
convexifies every fiber, Borsuk--Ulam puts two opposite minima
of one model on the same fiber. Their midpoint has zero means.
This is impossible since the optimized energy at zero means is
strictly above the minimum on a supercritical component.
Thus \(d_{\rm lin}=k\), even allowing edge coordinates in the map.

Taking sufficiently large positive weights on each of the \(p\)
disjoint subgraphs and zero elsewhere proves \(\iota\ge p\).
A connected graph with two independent cycles contains two cycles
meeting at one point, two disjoint cycles joined by a path, or
three internally disjoint paths between two vertices.
This follows by taking two distinct cycles and considering their
intersection or a shortest joining path. Contracting paths gives one
of three planar minors, respectively two triangles sharing one vertex,
two triangles joined by an edge, or \(K_4\) minus one edge.
Conversely a pseudoforest contains none of these as a minor, since
deletion and contraction preserve the pseudoforest property. For
each fixed minor the planar-minor packing and covering theorem
of Cames van Batenburg et al.~\cite{cames} gives a hitting set of
size \(O(p\log(p+1))\). Take the union of the three sets.
This proves the inequalities and the upper bound on the ratio, since
\(p\le\iota\) and \(p\le n\).
\end{proof}

\paragraph{The small example \(K_5\).}
For any orthogonal projection \(P\) of rank \(m\), write
\(s=P_{ii}+P_{jj}\), \(c=P_{ij}\) at an edge. The contribution to
\(\tr(A(z)P)\) is at least \(-2c^2/s\), interpreted as zero for
\(s=0\). Indeed \(2|c|\le s\), and the minimum of
\((s z^2-2cz)/(1-z^2)\) on \(|z|<1\), allowing an endpoint limit,
is \((\sqrt{s^2-4c^2}-s)/2\).
For nonzero \(c\), \(2/s\le(1/P_{ii}+1/P_{jj})/2\).
Using \(\sum_jP_{ij}^2=P_{ii}\) gives
\(\tr(A(z)P)\ge m-(n-m)/2\).
Consequently \(\iota\le\lfloor(n-1)/3\rfloor\). For \(K_5\) this
gives \(\iota=\iota_{\rm mix}=1\), whereas \(d_{\rm lin}=\sep=2\).

\subsection{Large girth without a uniform interaction bound}
\begin{proof}[Proof of sharpness]
Suppose there is no cycle of length at most \(m=2R+1\ge3\).
We prove
\begin{equation}\label{eq:largegirth}
 \iota\le\frac{\pi^2}{4m^2}\sum_i(1+(m-1)d_i).
\end{equation}
Truncate each \(|z_e|\) at \(1-1/m\), preserving the sign, to
obtain \(\widetilde z\). The edge eigenvalues in \eqref{eq:A} for
\(s=|z_e|\) are \(-s/(1+s)\) and \(s/(1-s)\).
Truncation increases the former by at most \(1/[2(2m-1)]\)
and decreases the latter in the same eigenbasis. Let
\(L_i=1+(m-1)d_i\), \(L=\diag(L_i)\) and
\(B=L^{-1/2}A(\widetilde z)L^{-1/2}\). Then \(B\preceq I\) by the
upper edge eigenvalue, and
\[
 L^{-1/2}A(z)L^{-1/2}\succeq B-m^{-2}I
\]
since \(d_i/[2(2m-1)L_i]\le m^{-2}\).

At any vertex \(i\) the induced ball of radius \(R\) is a tree
\(T\). Define \(B_T\) as above on this tree, keeping the original
\(L_i\)'s. Rooting it at \(i\) gives
\[
 A_T(\widetilde z)[x]=x_i^2+
 \sum_{u\to v}\frac{(x_v-\widetilde z_{uv}x_u)^2}
                         {1-\widetilde z_{uv}^2}
\]
with edges directed away from the root. The minimum at fixed root
is \(x_i^2\). Thus \(0\prec B_T\preceq I\) and
\((B_T^{-1})_{ii}=L_i\).
Using the Chebyshev polynomials of the first kind, set
\[
 P(x)=\left(\frac{1+2\sum_{j=1}^R T_j(1-2x)}{m}\right)^2,\qquad
 P(\sin^2\theta)=\left(\frac{\sin(m\theta)}{m\sin\theta}\right)^2.
\]
This polynomial is nonnegative everywhere, at least one for
\(x\le0\) since \(T_j(t)\ge1\) for \(t\ge1\), and at least
\(4/\pi^2\) on \([0,m^{-2}]\) by the sine formula with
\(0\le\theta\le\pi/(2m)\). On \((0,1]\) it is at most \(1/(m^2x)\).
Since its degree is \(2R\), closed walks contributing to \(P(B)_{ii}\)
cannot leave the ball or use a diagonal step at distance \(R\).
Thus \(P(B)_{ii}=P(B_T)_{ii}\le L_i/m^2\).
The number of eigenvalues of \(B\) at most \(m^{-2}\) is bounded by
\((\pi^2/4)\tr P(B)\), proving \eqref{eq:largegirth}.

For completeness, for sufficiently large even \(n\) put
\(g=\lfloor(\log_2 n)/2\rfloor\) and maximize the number of edges
among simple graphs of maximum degree three and girth at least \(g\).
If some degree is deficient, choose two units of deficiency at
\(u,v\), possibly equal, using parity. Any two distinct deficient
vertices have distance at most \(g-2\), else we can join them.
The two radius-\(g\) balls together have at most
\(2(1+3(2^g-1))<n\) vertices. Take \(x\) outside and a neighbor \(y\),
which exists since \(x\) is not deficient. Replace \(xy\) by
\(ux,vy\). A cycle using one new edge is long by distance. A cycle
using both either contains an old \(x,y\) path of length at least
\(g-1\) or crosses the distance between the two groups on an old
path. This contradicts maximality. Hence the graph is cubic.
Deletion to a pseudoforest requires \(3n/2-3k\le n-k\), so
\(k\ge n/4\), while \eqref{eq:largegirth} gives
\(\iota=O(n/\log n)\) by choosing the largest odd \(m<g\).
For odd \(n\) add one isolated vertex. This proves the matching
lower bound on the ratio.
\end{proof}

\section{A certificate based on total influence}\label{app:sharp}

The term \(b_n\) in \eqref{eq:box} treats every site as fully
sensitive to a reversal of the boundary spins. We give a bound
suitable for comparing many candidate sets on the same graph.
All arcs and operators in this appendix are on the original graph.

Choose \(c_e,s_e\ge0\) such that
\(\phi_{w_e}(x)\le c_e+s_ex\) for \(x\ge0\), and find
\begin{equation}\label{eq:dual}
 z\ge0,\qquad z\ge\one+S^\top\diag(s)z .
\end{equation}
Tangents suffice by concavity. Choosing large contact points makes
the slopes arbitrarily small, though at the cost of larger intercepts.
Write
\[
 \begin{gathered}
 p_e^P=\one_{\{\tail(e)\in P\}}\atanh w_e,\qquad
 H(P)=|P|+z^\top(c+p^P),\\
 b=\min\{b_n,\eta\max_i H(\{i\})\},\qquad
 v_D=\min\{b_n,\eta H(D)\}.
 \end{gathered}
\]
\begin{prop}[A shared certificate]\label{prop:certificate}
Under \eqref{eq:dual}, for every \(D\) of size \(r\),
\begin{equation}\label{eq:sharp}
 [M_D-\min\{b,b_{n-r}\}]_+\le 2E_D
       \le (1-v_D)M_D+v_D+b .
\end{equation}

\end{prop}
\begin{proof}
We bound the effect of the fixed spins on the assignment weights
and of a single fixed spin on the exact Gibbs law by the same
vector construction.

\smallskip\noindent\emph{Step 1. Total influence.}
Fix outgoing fields on arcs from \(P\) at \(\atanh w_e\), and update
all other fields using \eqref{eq:T} at zero external field, retaining
arcs entering \(P\). Denote the decreasing limit from the upper vector
by \(x(P)\). For \(A=\diag(s)S\) and \(x=x(P)\), we have
\[
 x\le c+p^P+Ax,\qquad
 \one^\top x\le z^\top(I-A)x\le z^\top(c+p^P).
\]

\smallskip\noindent\emph{Step 2. Assignment weights.}
Take \(P=D\). Compare a pair of opposite assignments
\(\sigma,-\sigma\) at the same field \(g\). Each clamped vertex
sends its prescribed boundary field, and the unconstrained vertices
have identical external fields in the two problems. By \eqref{eq:half}
and decreasing iteration, the absolute half-difference of any two
optimal systems of messages is bounded by \(x(D)\). Thus
\[
 \half\sum_i|m_i^\sigma(g)-m_i^{-\sigma}(g)|\le H(D).
\]
Along \(g=\lambda h\) each optimal value \(\Lambda_\sigma\) is a Lipschitz
convex function of \(\lambda\), being a maximum of affine functions
with uniformly bounded slopes. At a differentiability point all
optimizers give the same slope \(h^\top m^\sigma\). At zero the two
values agree by spin reversal. Integration gives
\[
 |\Lambda_\sigma(h)-\Lambda_\sigma(-h)|=
 |\Lambda_\sigma(h)-\Lambda_{-\sigma}(h)|\le 2\eta H(D).
\]
The weight comparison in \eqref{eq:TV} therefore allows \(v_D\)
in place of \(b_n\).

\smallskip\noindent\emph{Step 3. Exact local fields.}
Let \(F_i^{\rm ex}=\atanh m_i^{\rm ex}\) be the exact local field.
Differentiating the log ratio of the two fixed-spin partition functions
gives
\[
 \partial_{h_j}F_i^{\rm ex}=
 \half\big(\mathbb E[\sigma_j\mid\sigma_i=1]
                 -\mathbb E[\sigma_j\mid\sigma_i=-1]\big).
\]
This equals one at \(j=i\). For \(j\ne i\) we bound its absolute
value by \(\sum_{\head(e)=j}x_e\) with \(x=x(\{i\})\).

To see this, take any induced subgraph on \(W\subseteq V\setminus\{i\}\).
Compare its exact fields with external fields \(g_u\pm J_{iu}\)
for arbitrary \(g\), setting missing couplings to zero. Write \(d_j^W\)
for the absolute half-difference at \(j\). We claim
\[
 d_j^W\le |J_{ij}|+\sum_{\ell\in W:\ell\sim j} x_{\ell\to j}.
\]
The claim holds on a singleton. In either system with fields \(h'\),
remove \(j\) and change its neighbors' shifts successively from
\(-J_{j\ell}\) to \(+J_{j\ell}\). Telescoping the log partition
ratio yields
\[
 F_j^W(h')=h'_j+\sum_{\ell\in W:\ell\sim j}
 \phi_{t_{j\ell}}\big(F_\ell^{W\setminus\{j\}}(\widetilde h^{(\ell)})\big).
\]
Here the shift at \(\ell\) is zero, and other neighbors receive the
positive or negative shift according to their place in this order.
The term follows by taking half the log ratio of
\(\cosh J_{j\ell}\pm m_\ell\sinh J_{j\ell}\).
Using the same order on both sides preserves their field difference
on the smaller graph. By induction and \eqref{eq:half} the contribution
at \(\ell\) to the half-difference is at most
\[
 \phi_{w_{j\ell}}\left(|J_{i\ell}|+
       \sum_{a\in W\setminus\{j\}:a\sim\ell}x_{a\to\ell}\right)
 \le x_{\ell\to j}.
\]
This proves the claim. On the full residual graph the Lipschitz
bound for \(\tanh\) gives the desired derivative estimate. Summing
over \(j\) gives at most \(H(\{i\})\). Integrating from zero proves
\(\|m^{\rm ex}\|_\infty\le b\). This applies also to the decoupled
input in the lower bound of Theorem~\ref{thm:box}, proving
\eqref{eq:sharp}.
\end{proof}

For a rational certificate one may choose the hyperbolic tangent of
each contact point to be rational, say \(a_e\). The slope is
\(w_e(1-a_e^2)/(1-w_e^2a_e^2)\). Bound the intercept
\(\atanh(w_ea_e)-s_e\atanh a_e\) from above using
\[
 u+u^3/3\le\atanh u\le u+u^3/[3(1-u^2)],\qquad 0\le u<1.
\]
These inequalities follow by summing the positive Taylor series.
If a proposed positive vector \(y\) has
\(m=\min_e(y-S^\top\diag(s)y)_e>0\), then \(z=y/m\) satisfies
\eqref{eq:dual}. The means of generating \(y\) and the contact
points do not affect the validity of the test.

\section{Residual cycles, pressure and susceptibility}\label{app:cycles}

Assume \(R_D(w)<1\) throughout this appendix. Put \(U=V\setminus D\)
and, for \(X\subseteq U\), write
\[
  L_X=-\log\det(I-\B_{w|_{G[X]}}),\qquad
  F(h)=\sum_s e^{\Lambda_s(h)} .
\]
Here \(F\) is a partition estimate, distinguished from the reduced
free energy \(F_{J,h}\) by its argument. We first control the
assignment probabilities at arbitrary fields. We then use two
additional clamps to bound the off-diagonal susceptibility error.

\subsection{An interval shared by all assignments}\label{sec:pressure}
\begin{prop}[Common log partition interval]\label{prop:pressure}
Write \(\ell(z)=-\log\det(I-\B_z(G[U]))\), \(L=\ell(|t|)\)
and \(S_t=\ell(t)\). The logs are real by continuation from zero.
For the exact fixed-assignment partition function \(Z_s\), we have
\begin{equation}\label{eq:pressure}
  -\frac{L-S_t}{2}\le \log Z_s-\Lambda_s\le\frac{L+S_t}{4}.
\end{equation}
The interval has width at most \(L_U\), since \(|S_t|\le L\le L_U\)
by the absolutely convergent trace expansion. Summing positive terms
preserves the bounds on the log ratio, so \(|\log Z-\log F|\le L_U\).
For an event determined by \(D\), the log odds differ by at most
\(L_U\) whenever both sides of the event are nonempty. The probability
error is at most \(\tanh(L_U/4)\), the largest increment of the
logistic function on an interval of length \(L_U\). These statements
apply at arbitrary boundary fields.
\end{prop}
\begin{proof}
We interpolate between the two variational optima by transferring
one edge at a time into an exact joint law at prescribed means.

\smallskip\noindent\emph{Step 1. Constrained variational problems.}
Absorb the clamped interactions into the fields and drop common
constants. Work on the residual graph, omitting zero edges. For a
set of edges \(A\) define the constrained entropy and the pair term
\[
 \begin{aligned}
 S_A(m)&=\max_{\nu:\,\mathbb E_\nu\sigma=m}
     \left(H(\nu)+\sum_{ij\in A}J_{ij}\mathbb E_\nu\sigma_i\sigma_j\right),\\
 f_u(a,b)&=\max_{Q:\,\mathbb E_Q(X,Y)=(a,b)}
                  \big(u\mathbb E_Q XY-I_Q(X;Y)\big).
 \end{aligned}
\]
Here \(\nu\) is a law on the whole residual configuration, \(Q\)
is a binary pair law, and \(I_Q\) is mutual information. Consider
\[
       \Phi_A(m)=S_A(m)+h^\top m+\sum_{ij\notin A}f_{J_{ij}}(m_i,m_j),
\]
with the sum over residual edges. At \(A=\varnothing\),
\(S_A\) is the sum of the singleton entropies, so the maximum of
\(\Phi_A\) is the Bethe log partition estimate. With all edges in
\(A\) its maximum is the exact log partition function. We bound the
increment upon adding one edge at a time uniformly in \(m\).

\smallskip\noindent\emph{Step 2. A single edge.}
For \(e=ij\notin A\) flip spin \(j\) if necessary so \(J_e>0\).
Fix interior \(m\) and vary the coupling on \(e\) from zero to \(J_e\).
The optimizing law for \(S_{A\cup\{e\}}\) is positive by mixing
with a positive product law of the same means. It is the Gibbs law
with the indicated interactions and adjusted fields enforcing \(m\),
by Lagrange multipliers. The covariance of the spins is positive
definite, so the fields vary smoothly. At coupling \(u\), remove
\(e\) while keeping these adjusted fields. Let \(K(u)\) be one
quarter of the log cross ratio of the resulting \(ij\) table.
Restoring the edge adds \(u\) to this number. If \(c_v\) denotes
the product moment with fixed means \(m_i,m_j\) and cross ratio
\(e^{4v}\), the envelope derivative gives
\[
 \Phi_{A\cup\{e\}}(m)-\Phi_A(m)
             =\int_0^{J_e}(c_{u+K(u)}-c_u)\,du .
\]
For its four cells \(p_{xy}\), differentiation of the log cross ratio
gives \(0<c'_v=16/(\sum_{xy}1/p_{xy})\le 1-\tanh^2v\).
Indeed \(a=\sqrt{p_{++}p_{--}}\), \(b=\sqrt{p_{+-}p_{-+}}\)
satisfy \(a/b=e^{2v}\), \(2(a+b)\le1\), and the denominator is
at least \(2/a+2/b\).

\smallskip\noindent\emph{Step 3. Signed paths.}
For a simple cycle \(C\) write \(x_C=\prod_{f\in C}|t_f|\) and
\(\epsilon_C=\prod_{f\in C}\sgn t_f\). Among cycles closed by
adding \(e\), put
\[
       k_\pm=\sum_{\epsilon_C=\pm1}\atanh(x_C/|t_e|).
\]
We have \(-k_-\le K(u)\le k_+\) independently of the adjusted fields.
To prove this, express the effective coupling as half the difference
of the exact fields at \(i\) with \(j\) fixed to the two signs.
Use the same telescoping identity as in Appendix~\ref{app:sharp}
after removing \(i\). A direct edge contributes its coupling.
A term through neighbor \(v\ne j\) has sign given by the product
of the edge sign and the sign of the smaller problem's effective
coupling. Its magnitude is bounded by \(\phi_{|t_{iv}|}\) of the
absolute smaller coupling, by \eqref{eq:half}. This function is
subadditive on the nonnegative half-line by concavity and vanishes
at zero. Since \(\phi_a(\atanh b)=\atanh(ab)\), induction on the
number of vertices bounds each sign by the sum over simple paths
of that sign. Closing the path by the now positive edge \(e\)
gives precisely the stated cycle sums.

Integrating the derivative bound on \(c_v\), then integrating in
\(u\), encloses the increment between
\(\log(1-|t_e|\tanh k_-)\) and \(\log(1+|t_e|\tanh k_+)\).
Continuity extends this to boundary marginals. Indeed each marginal
can be adjusted by independently flipping just the required excess
mass of one sign, at a total variation cost bounded by the sum of
the marginal changes. Apply continuity of entropy and compactness.
The upper increment is at most
\(\sum_{\epsilon_C=1}-\log(1-x_C)\) by subadditivity of \(\tanh\)
and \(1+\sum x_C\le\prod(1+x_C)\).
The magnitude of the lower endpoint is at most
\(2\sum_{\epsilon_C=-1}\atanh x_C\), using
\(-\log(1-z)\le2\atanh z\) and subadditivity of \(\phi_{|t_e|}\).
These uniform bounds survive maximization, and each cycle closes once.

\smallskip\noindent\emph{Step 4. Counting repetitions.}
In \(\ell(z)=\sum_{j\ge1}\tr(\B_z^j)/j\), an undirected simple
cycle repeated \(q\) times contributes \(2x_C^q/q\) at absolute
weights, counting its two orientations and possible starting edges.
In \(L+S_t\) all repetitions of positive cycles contribute
\(-4\log(1-x_C)\) per cycle. In \(L-S_t\) odd repetitions of negative
cycles contribute \(4\atanh x_C\). All omitted terms are nonnegative.
This proves \eqref{eq:pressure}.
\end{proof}
For nonnegative internal couplings the upper bound reduces to
\(L/2\), as in the zero-field bound of Saade et al.~\cite{saade}.

\subsection{Bounding the full response by return walks}\label{sec:returns}
Write \(\ret_i(X)\) for the nonempty return sum on \(X\), zero outside,
and \(\ret_i=\ret_i(U)\), \(\ret_*=\max_i \ret_i\). Let
\[
 T_i=\sum_{\gamma:i\leadsto i,\ |\gamma|>0} (1+|\gamma|)w(\gamma),
 \qquad M_j=\max_{v\in U}N_{vj},
\]
with empty quantities zero. These sums converge absolutely.
\begin{lemma}[Two additional clamps]\label{lem:off}
For distinct \(i,j\) we have
\begin{equation}\label{eq:off}
 |\Delta_{ij}|\le
 4(\ret_i+M_jT_i)+2\ret_j(U\setminus\{i\})+
 2\tanh(L_{U\setminus\{i,j\}}/4).
\end{equation}
\end{lemma}
\begin{proof}
This estimate uses an identity for additional clamping. Directly
differentiating a uniform pressure bound would not justify it.

\smallskip\noindent\emph{Step 1. Forcing one spin.}
Fix any base field \(h\), set \(f(t)=F(h+\sigma t e_i)\) for a sign
\(\sigma\), and denote by \(A_\sigma\) the estimate at the base
field with spin \(i\) additionally fixed at \(\sigma\). If already
clamped, restrict the sum to that sign. We have
\begin{equation}\label{eq:force}
 2A_\sigma=F(h)+\sigma\partial_iF(h)+I_\sigma,\qquad
 I_\sigma=\int_0^\infty e^{-t}(f''(t)-f(t))\,dt.
\end{equation}
To see the endpoint, in each slice maximize its original objective
plus \(t(\sigma m_i-1)\). By compactness every limiting optimizer
lies on the specified face and optimizes the original objective there.
On this face the incident pair entropies cancel the corresponding
singleton terms as in Lemma~\ref{lem:interior}. The remaining problem
is exactly the additionally clamped one. Its solution is unique by
strict subcriticality. Thus \(e^{-t}f(t)\) and \(e^{-t}f'(t)\) both
tend to \(A_\sigma\). Terms already fixed to the opposite sign decay
exponentially. The same limits hold after one derivative in \(h_j\),
with limit \(\partial_j A_\sigma\). This follows from the envelope
identity and \(|\chi^s_{ij}|\le v_i^s N_{ij}\to0\) on surviving
slices, by \eqref{eq:walk}. Integrate the derivative of
\(e^{-t}(f'+f)\) to obtain \eqref{eq:force}.

\smallskip\noindent\emph{Step 2. Controlling the differentiated remainder.}
Using the notation of Theorem~\ref{thm:diag}, we have
\(f''-f=\sum_s e^{\Lambda_s}v_i^s C_i^s\) along the field ray. Further,
\[
 \int_0^\infty e^{-t}\sum_s e^{\Lambda_s}v_i^s\,dt
 \le 2\int_0^\infty e^{-t}(f-f')\,dt=2(F(h)-A_\sigma),
\]
by \(1-m^2\le2(1-\sigma m)\).
The derivative in \(h_j\) of any cavity or full field in a slice
has magnitude at most \(M_j\), by the corresponding walks ending
at that site. Hence \(|\partial_j v_i^s|\le2v_i^s M_j\).
For a nonzero coupling
\(\left|\partial_x\log|\phi'_t(x)|\right|
=2|\tanh x|(1-t^2)/(1-t^2\tanh^2x)\le2\).
Differentiating the return products gives
\(|\partial_j C_i^s|\le2M_j(T_i-\ret_i)\). Zero edges contribute zero.
Using \(|\partial_j \Lambda_s|\le1\), first at a finite integration limit
and then passing to the endpoint as above, we obtain
\[
 |I_\sigma|\le2\ret_iF(h),\qquad
 |\partial_j I_\sigma|\le2(\ret_i+2M_jT_i)F(h).
\]

\smallskip\noindent\emph{Step 3. The second clamp.}
Now take \(h=0\), where all first derivatives of \(F\) vanish.
Subtract \eqref{eq:force} times \(\partial_j\log A_+\) from its
\(h_j\) derivative for the positive sign. Since
\(|\partial_j\log A_+|\le1\), this yields
\[
         |\partial_j\log A_+-\bh_{ij}|\le4(\ret_i+M_j T_i).
\]
Keeping \(i=+1\), apply \eqref{eq:force} again at \(j\) for both
signs. Put \(\mu=(A_{++}-A_{+-})/(A_{++}+A_{+-})\).
Multiplying the two identities by \(1-\mu,-(1+\mu)\) and adding
gives \(|\mu-\partial_j\log A_+|\le2\ret_j(U\setminus\{i\})\).
By spin reversal the exact conditional mean of \(j\) at \(i=+1\)
is \(\chi_{ij}(0)\). Applying the probability bound following
\eqref{eq:pressure} to this conditional problem with \(j\) clamped
bounds \(|\mu-\chi_{ij}(0)|\) by the last term of \eqref{eq:off}.

\end{proof}

\begin{prop}\label{prop:fullrow}
For \(n\ge1\), let \(C_G=1+(n-1)(14+32|E|+n/6)\). Then
\[
 \ret_*\le\max_{|t|\le w}\|\Delta(t)\one\|_\infty
              \le K_D(w)\le C_G \ret_* .
\]
\end{prop}
\begin{proof}
For the lower bound use the positive residual model of
Theorem~\ref{thm:diag}. Its exact correlations are bounded by \(N\)
on \(U\)~\cite{saade}. Indeed in the zero-field expansion of the
two-point numerator each edge set with exactly \(i,j\) of odd
degree contains a simple path between them. Removing such a path
leaves an even edge set. Summing over paths and even sets independently
and dividing by the even-set sum proves the bound. The diagonal
inequality holds as well. Thus no cancellation reduces the row sum.

For \(\ret_*\ge1\) use positive semidefiniteness of \(\bh\) and its diagonal
bound to get \(|\Delta_{ij}|\le 2+\ret_*\le3\ret_*\). For \(\ret_*\le1\), positivity
of \(N\) as a quadratic form gives \(M_j\le 1+\ret_*\le2\).
The trace expansion counts only returns that also avoid reversal
at the join, of length at least three, so \(L_X\le n\ret_*/3\).
To bound \(T_i\), mark one traversal of a given directed edge in a
return walk at \(i\). Cut out the segment from just after the first
traversal of that edge through the marked traversal, empty if they
coincide. The remaining walk is still nonbacktracking and uses the
edge. The removed segment is a return at its head. Reinsertion after
the first traversal recovers the marked walk. The product of the two
weight sums therefore bounds the marked sum by \(\ret_i(1+\ret_*)\).
Summing over directed edges gives
\(T_i\le[1+2|E|(1+\ret_*)]\ret_i\le(1+4|E|)\ret_i\).
Equation~\eqref{eq:off} now gives the asserted row bound.
\end{proof}

\subsection{Leading coefficients at high temperature}
\begin{prop}[Shortest residual cycles]\label{prop:shortest}
Let the residual graph have girth \(g<\infty\). Put \(t=\lambda a\)
on the whole graph with \(|a|\le w\), extending \(a\) by zero on
nonedges. For each undirected residual simple cycle write
\(p_C=\prod_{e\in C}a_e\). As \(\lambda\downarrow0\), uniformly in \(a\),
\begin{equation}\label{eq:girth}
 \begin{aligned}
 \Delta_{ii}(\lambda a)&=
 2\sum_{C\ni i,\ |C|\in\{g,g+1\}}\lambda^{|C|}p_C
     +O(\lambda^{g+2}),\\
 \Delta_{ij}(\lambda a)&=
 2\lambda^{g+1}a_{ij}
 \sum_{\substack{|C|=g\\ V(C)\cap\{i,j\}\ne\varnothing}}p_C
       +O(\lambda^{g+2}),\qquad i\ne j .
 \end{aligned}
\end{equation}
An edge of a shortest cycle enters the second formula only once
per cycle. Even an edge incident to a clamped spin can contribute.
\end{prop}

\begin{proof}
\smallskip\noindent\emph{Step 1. Surviving terms.}
Use the binary loop expansion~\cite{loops} in each slice. In fact
the product of the edge beliefs times the singleton beliefs to the
powers \(1-d_i\), using residual degrees, is proportional to the Gibbs
weight by \eqref{eq:bp}. Taking the formal local expectation of
the log identity with the consistent tables gives log proportionality
constant \(-\Lambda_s\) relative to the unnormalized weight including the
clamped terms. Dividing each pair law by the product of its marginals
therefore gives
\[
 \frac{Z_s}{e^{\Lambda_s}}=\mathbb E_{\prod_i b_i^s}
    \prod_{ij\in E(U)}
   \left(1+\gamma_{ij}^s
       \frac{\sigma_i-m_i^s}{\sqrt{v_i^s}}
       \frac{\sigma_j-m_j^s}{\sqrt{v_j^s}}\right),
\]
where \(\gamma_{ij}^s\) is the slice Pearson correlation. In the expansion
a vertex of degree one in the selected edges makes that term vanish.
Each edge contributes \(O(\lambda)\). A nonempty selected set with
no leaves and at most \(g+1\) edges must be a simple cycle. Indeed
an extra edge on a shortest cycle would have to be a chord, excluded
by simplicity and the girth. The contribution of a simple cycle is
the product of its correlations.

\smallskip\noindent\emph{Step 2. The first correction to a cycle.}
Set \(y_i=\tanh h_i\) for free vertices and temporarily \(y_i=s_i\)
for fixed ones. The cavity magnetization for \(i\to j\) has expansion
\[
 u_{i|j}=y_i+\lambda(1-y_i^2)
        \sum_{k\sim i,\ k\ne j}a_{ik}y_k+O(\lambda^2)
\]
including fixed neighbors. Substituting into \eqref{eq:corr}, each
shortest cycle contributes
\[
 \lambda^g p_C\prod_{i\in C}(1-y_i^2)
  \left(1-2\lambda\sum_{ij:\{i,j\}\cap V(C)\ne\varnothing}
                         a_{ij}y_i y_j+O(\lambda^2)\right).
\]
A cycle edge contributes once at each end. An outgoing edge
contributes twice at the cycle end. For length \(g+1\) only the
constant inside parentheses is needed.

\smallskip\noindent\emph{Step 3. Mixing and differentiating.}
In \(Z/F=\sum_s q_s Z_s/e^{\Lambda_s}\) the leading term of each cycle
is independent of \(s\), so the first-order changes in \(q_s\)
sum to zero. In the correction term average over the independent
assignment law at \(\lambda=0\), replacing \(y_i\) by \(\tanh h_i\)
also on \(D\). Squaring the leading correction in taking the log
has order \(2g\ge g+2\). Joint analyticity near zero permits two field
derivatives with the same uniform order of remainder by compactness.
Taking \(-\nabla_h^2\log(Z/F)\) at zero gives \eqref{eq:girth}.
\end{proof}

Let \(W_i\) be the sum of \(w(C)\) over shortest residual cycles
through \(i\), and \(W_{ij}\) the sum over such cycles meeting
\(\{i,j\}\). The leading triangle inequalities are attained
simultaneously at \(a=w\). Consequently, writing \(\Delta^\circ\)
for the matrix with its diagonal set to zero,
\[
 \begin{aligned}
 K_D(\lambda w)&=2\lambda^g\max_i W_i+O(\lambda^{g+1}),\\
 \max_{|a|\le w}\|\Delta^\circ(\lambda a)\|_{\rm row}
 &=2\lambda^{g+1}\max_i\sum_{j\ne i}w_{ij} W_{ij}
                                      +O(\lambda^{g+2}).
 \end{aligned}
\]
Thus the worst response error is \(O(\lambda^{k+1})\) exactly when
the clamped set hits all cycles of length at most \(k\). If the estimated
diagonal is set to one at zero field, hitting cycles of length at
most \(k-1\) suffices and is necessary. One implementation at weak
fields is to return
\(\mh_i(h)+(1-\bh_{ii}(0))h_i\). This changes the linear term of
the estimator. It carries no general guarantee at large fields.

\section{Numerical comparisons and reproducibility}\label{app:example}

\subsection{An instance verifiable by integer arithmetic}\label{sec:integer}
The graph of Figure~\ref{fig:sep} has the following edges. Each
entry lists an unordered pair and the integer \(10^6 w_{ij}\).
The field bound satisfies \(a=\tanh\eta=1/10000\).
\begin{center}
\small
\begin{tabular}{@{}rr@{\qquad}rr@{\qquad}rr@{}}
\toprule
\(ij\)&weight&\(ij\)&weight&\(ij\)&weight\\
\midrule
\(0,6\)&520368&\(2,12\)&642293&\(6,9\)&509868\\
\(0,8\)&607874&\(2,13\)&497617&\(6,11\)&613708\\
\(0,10\)&614291&\(3,4\)&583956&\(7,8\)&544870\\
\(1,3\)&568205&\(3,5\)&602624&\(7,11\)&630042\\
\(1,5\)&644043&\(4,10\)&528535&\(7,13\)&545453\\
\(1,12\)&597957&\(4,12\)&574039&\(9,11\)&540203\\
\(2,10\)&560038&\(5,8\)&516285&\(9,13\)&564705\\
\bottomrule
\end{tabular}
\end{center}
The table below gives outward enclosures after each deletion. The
two best radii belong to vertices 12 and 10. The upper endpoint for
the error at 10 lies below every other lower endpoint.
\begin{center}
\small
\begin{tabular}{@{}rrr@{}}
\toprule
Deleted vertex & \(R_D\) & \(E_D\)\\
\midrule
0& \([1.0352975,1.0352976]\)& \([.305935,.307557]\)\\
1& \([1.0368143,1.0368144]\)& \([.301837,.303465]\)\\
2& \([1.0315220,1.0315221]\)& \([.280371,.282028]\)\\
3& \([1.0402951,1.0402952]\)& \([.311690,.313303]\)\\
4& \([1.0357779,1.0357780]\)& \([.301406,.303034]\)\\
5& \([1.0348453,1.0348454]\)& \([.294119,.295757]\)\\
6& \([1.0640119,1.0640120]\)& \([.368566,.370100]\)\\
7& \([1.0519756,1.0519757]\)& \([.346027,.347593]\)\\
8& \([1.0327322,1.0327323]\)& \([.292264,.293905]\)\\
9& \([1.0690587,1.0690588]\)& \([.375882,.377406]\)\\
10& \([1.0307909,1.0307910]\)& \([.274020,.275687]\)\\
11& \([1.0637185,1.0637186]\)& \([.366656,.368192]\)\\
12& \([1.0292474,1.0292475]\)& \([.279311,.280970]\)\\
13& \([1.0558381,1.0558382]\)& \([.355119,.356672]\)\\
\bottomrule
\end{tabular}
\end{center}

Here are two independent calculations for the two columns.
For the first, on each residual graph put \(B=\B_w\) and
\(y=[10^6(I+B)]^{600}\one\). The minimum and maximum of
\((By)_e/y_e\) enclose the radius by diagonal scaling and the
row-sum bounds.

For the second, write \(x_e=\tanh p_e\). With \(I\) the arcs
entering the source of \(e\) except \(\bar e\), set
\[
 P_I=(1+a)\prod_{f\in I}(1+x_f),\qquad
 Q_I=(1-a)\prod_{f\in I}(1-x_f),\qquad
 {\cal G}_e(x)=w_e\frac{P_I-Q_I}{P_I+Q_I}.
\]
This is \eqref{eq:T} in the new coordinates. Compute 2000 synchronous
iterations, one vector starting at zero and one at \(w\). Round each
updated coordinate down for the first vector and up for the second
to the grid \(10^{-14}\mathbb Z\), using exact integer products and
division. Monotonicity preserves a bracket at every step. Compute the
maximum site magnetization on each side by the same ratio using all
incoming arcs and omitting the multiplier \(w_e\), again rounding
outwards. Apply \eqref{eq:box} with
\[
 b_j=\frac{10001^j-9999^j}{10001^j+9999^j},\qquad j=13,14 .
\]
These steps verify both columns independently of any numerical
stopping rule.

The shortlist can also be verified by integer arithmetic. On the
undeleted graph set \(P=[10^6(I+\B_w)]^{90}\), which has all entries
positive. With \(f=0\to6\), each \(y_e/y_f\) lies between the
smallest and largest \(P_{ej}/P_{fj}\) over columns \(j\), since
\(Py\) is proportional to \(y\). Substitution in \eqref{eq:sensitivity}
with \(y_f=1\) gives \(g_i>6.310\) for \(i\in\{1,3,12,5\}\) and
\(g_i<6.103\) elsewhere. Rational inversion in the Mpower formula
of Section~\ref{sec:timing} gives the unique maximizer \(1\).

\subsection{One clamp on small graphs}
\noindent\textbf{Methods compared.}
Mpower~\cite{wj} scores returning walks on the current 2-core
with a correction for immediate returns. CI Propagation~\cite{ci}
starts from the unweighted Perron ranking. Weighted CI uses
\eqref{eq:sensitivity} and recomputes its ranking after a deletion.
Pseudo-greedy~\cite{wd} pools proposals from different heuristics
and ranks them by estimates of the partition function after clamping.
We report two variants on the positive upper model, using a double
loop or BP for the conditional evaluations. Implementation details follow in
Section~\ref{sec:timing}.

We used 16 graphs of each of three kinds on 14 vertices.
These were connected simple cubic graphs, connected simple
4-regular graphs and cycles with 14 random chords. We calibrated
the undeleted radius near \(1+2/n\) and set \(\tanh\eta=10^{-4}\).
Table~\ref{tab:main} uses fixed sets. The random pool keeps Mpower
and samples the remaining vertices uniformly without replacement.

\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
& & \multicolumn{4}{c}{Magnetization shortlist vs.\ method}&\\
\cmidrule(lr){3-6}
Method & Mean \(E_D\) & Wins & Losses & Same & Open & ms\\
\midrule
Mpower & \([.203,.205]\) & 34&0&12&2& .0044\\
CI Propagation & \([.187,.190]\) &32&0&15&1& .0008\\
Weighted CI & \([.157,.160]\) &15&0&30&3& .0060\\
PG, double loop & \([.161,.164]\) &18&0&27&3& 1.7635\\
PG, BP & \([.161,.164]\) &18&0&27&3& .2207\\
Random pool & \([.164,.167]\) &22&1&22&3& .1389\\
Shortlist, radius & \([.150,.152]\) &1&0&44&3& .0392\\
Shortlist, \(S_D\) & \([.149,.152]\) &---&---&---&---& .1598\\
All vertices, \(S_D\) & \([.149,.152]\) &0&2&46&0& .4000\\
\bottomrule
\end{tabular}
\caption{One clamp, 48 graphs. The intervals average certified
lower and upper bounds on the box risk across the 48 graphs,
rounded outwards. They are not confidence intervals. A win
means that the magnetization shortlist has strictly smaller certified
error. Same denotes identical sets. Open denotes different sets
with overlapping intervals. PG denotes upper-model pseudo-greedy.
Times are median selection times on the implementation and
hardware of Section~\ref{sec:timing}.}\label{tab:main}
\end{table}

Exhaustive score minimization yielded a certificate of unique
optimality for \(E_D\) on 31 graphs. It agreed with unrestricted
radius minimization on 43. In two of the five disagreements both
the true optimum and the radius minimizer were certified unique
and different. The shortlist recovered the exhaustive score choice
on 46 graphs. Its 15 certified improvements over weighted CI
occurred on ten cubic and five 4-regular graphs. Unweighted CI ties
all vertices initially on regular graphs.

On the same pool, the paired mean of \(E_{\rm radius}-E_{\rm score}\)
lies in \([-.000077,.000238]\), using zero difference for identical
sets. This is a deterministic enclosure, with no sampling uncertainty
modeled. The faster radius comparison took roughly one quarter of
the selection time. Dropping the Mpower proposal left all 48 primary
magnetization choices unchanged in a separate diagnostic.

\subsection{Two clamps and larger graphs}
Keeping \(\tanh\eta=10^{-4}\) on the same 48 small graphs, we
rescaled the weights so the smallest two-deletion radius was near one.
The calibration changed, so these are not matched comparisons
of one clamp against two at fixed weights.
Table~\ref{tab:two} shows the cost of screening.
The optimal pair for the true worst error was certified unique
on every graph.
The shortlist contained the optimal pair only 21 times, on
3 cubic graphs, 2 of degree four and all 16 cycles with chords.
Radius and magnetization scoring agreed on every restricted pool.
Even over all 91 pairs the numerical radius minimizer agreed
with the certified error minimizer on all 48 graphs. Only the
error ranking here carries a certificate of unique optimality.
The shortlist beat sequential weighted CI 16 times, lost 19 times
and returned the same pair 13 times. Its paired mean excess error
was in \([.010317,.012941]\).

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Method & Mean \(E_D\) & Optimal pairs out of 48 & ms\\
\midrule
All pairs, \(S_D\) & \([.065,.068]\)&48&2.6793\\
Shortlist, \(S_D\) & \([.131,.134]\)&21&.4048\\
Sequential weighted CI & \([.119,.122]\)&20&.0122\\
PG, double loop & \([.186,.188]\)&13&5.5958\\
\bottomrule
\end{tabular}
\caption{Two clamps with the best residual radius near one. Mean
risk intervals and median selection times follow Table~\ref{tab:main}.
The count is the number of times a rule found the unique optimum.}\label{tab:two}
\end{table}

For each \(n=64,256,1024\), we used eight graphs per family, one
clamp, and the primary field and undeleted-radius prescription.
At 256 vertices the shortlist recovered the numerical exhaustive
choice in 23 of 24 cases. At 1024 vertices it agreed with weighted
CI in 20 cases. The other four comparisons of \(E_D\) were unresolved.
It had smaller \(S_D\) than upper-model pseudo-greedy on all 24
graphs, yet the intervals for \(E_D\) overlapped in every case.
At these sizes we certified only the returned sets. Exhaustive
numerical rankings at 64 and 256 vertices give no optimality
certificate. At 1024 we omitted exhaustive scoring.
Table~\ref{tab:large} reports selection times.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Selection time (ms) & 64 & 256 & 1024\\
\midrule
Weighted CI & .0266 & .110 & .458\\
Shortlist, radius & .179 & .771 & 3.171\\
Shortlist, \(S_D\) & 1.147 & 6.398 & 36.567\\
Exhaustive, \(S_D\) & 14.96 & 334.96 & ---\\
Pseudo-greedy, upper model (BP) & 2.251 & 16.509 & 123.319\\
Pseudo-greedy, realized input & 2.729 & 12.622 & 58.669\\
\bottomrule
\end{tabular}
\caption{Median times over 24 graphs per column. The last row uses
uniform random fields in \([-\eta,\eta]\) and independently reverses each upper coupling with
probability .15. Tree generation is included. Excluding it gives
35.17 ms in the last cell. Exhaustive search was omitted at 1024.}
\label{tab:large}
\end{table}

\subsection{A finite bank of realized inputs}
On the primary graphs, we compared conditional BP with variable
elimination on 12 common inputs per graph. Table~\ref{tab:bank}
includes an adaptive version of pseudo-greedy that selects anew on
each realized input. It lies outside the fixed-set guarantee.
Every input retains nonzero interactions at the clamped site,
so none realizes the decoupling in the proof of Theorem~\ref{thm:box}.
The finite maxima are orders of magnitude smaller than the box risks. Upper-model pseudo-greedy
also had lower average site error and log partition error than
the magnetization shortlist.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
&\multicolumn{2}{c}{Site error \(\times 10^6\)}&&\\
\cmidrule(lr){2-3}
Method & Maximum & Mean & \(\lvert\Delta\log Z\rvert\) & Total ms\\
\midrule
Shortlist, \(S_D\)&77.145&7.807&.09728&.17983\\
Weighted CI&80.106&7.946&.09636&.02425\\
Shortlist, radius&77.051&7.830&.09830&.05819\\
PG, upper model (double loop)&79.670&7.742&.09347&1.78629\\
PG, adaptive&82.662&9.371&.11999&.55600\\
\bottomrule
\end{tabular}
\caption{Realized errors on 48 graphs. Take the maximum or mean
absolute probability error over sites and inputs within each graph,
then average across graphs. The log partition column is a mean.
Time includes selection and inference on one input of the type
specified in Table~\ref{tab:large}.}\label{tab:bank}
\end{table}

\subsection{Graph samples and field assignments}
We label vertices from zero. For graph generation use CPython 3.12
\texttt{random.Random} initialized with the string
\texttt{94320261224/}\(n\)\texttt{/}\(f\)\texttt{/}\(i\),
where \(f\) is \texttt{rr3}, \texttt{rr4} or \texttt{chord}, and
\(i\) runs from zero through 15 at \(n=14\) and through 7 otherwise.
For degree \(d\) shuffle \(d\) concatenated copies of the vertex
list, pair consecutive stubs and repeat until the graph is simple
and connected. In the third family start with the cycle in vertex
order, draw distinct endpoints uniformly and add the edge if new
until there are \(2n\) edges. Draw independent integer weights from
850 through 1150 in lexicographic edge order. Rescale together to
the target radius, then round each weight to a multiple of \(10^{-6}\).
In Table~\ref{tab:matched} both budgets use the same target \(1+2/n\)
before deletion. Only Table~\ref{tab:two} targets one for the
smallest radius over pairs. Rounding need not preserve equality. The graph above has
\(f=\texttt{rr3}\), \(i=14\), and target \(1+2/n\) before deletion.

For the common input bank use SplitMix64 with base seed
\(94320261224+10^6n+10^4f'+i\), where \(f'=0,1,2\) in the family
order above. Add \(100003j\) for input \(j\), \(9440003\) for tree
generation and \(9440007\) for random screening. Input 0 is the
positive upper model with all fields \(\eta\). Other inputs have
independent uniform fields on \([-\eta,\eta]\). Input 1 retains the
positive weights. Inputs 2 through 6 flip each edge independently
with probability .15. Inputs 7 through 11 use independent signs
and independent uniform fractions in \([.7,1]\) of the upper weights.
All these operations apply to \(t=\tanh J\).

\subsection{Selection, certification and timing}\label{sec:timing}
We used double precision to propose sets. The initial top four
use the lower index for equal floating-point scores. In a
lexicographic scan we changed the incumbent only for an improvement
greater than \(10^{-12}\) for \(S_D\) and the radius, and
\(10^{-10}\) for sequential CI and pseudo-greedy log scores. Sequential Mpower recomputes the 2-core after deletion.
On a core of size \(d+1\), form \(C_{ij}=w_{ij}/d\) on edges and
zero elsewhere, and maximize
\([(I-C)^{-1}]_{ii}-1/(1-(C^2)_{ii})\).
The weighted version of CI recomputes the Perron vector after each
deletion. The unweighted CI Propagation baseline masks deleted
contributions. We used a diagonal shift of .5 for power iteration,
tolerance \(2\cdot10^{-11}\), and a cap of 3200 iterations. The
random pool includes the Mpower proposal and fills the remaining
places by uniform sampling without replacement to the shortlist size.

For the score we used the update \({\cal G}\) starting at \(.35w\)
with Anderson acceleration of depth three and a plain iteration
fallback. The numerical residual target was \(1.5\cdot10^{-14}\).
For certification round \(10^{14}x_e\) to the nearest integer \(z_e\)
and try
\[
 x_e^\pm=10^{-14}(z_e\pm(\lfloor z_e/p\rfloor+1)),\qquad
 p=10^8,10^7,10^6,10^5.
\]
Require nonnegative ordered vectors strictly below one with
\(x^-\le{\cal G}(x^-)\), \({\cal G}(x^+)\le x^+\) by integer
cross multiplication. Uniqueness at positive field proves the bracket.
We used \eqref{eq:sharp} to improve \eqref{eq:box}, proposing tangent
points by 120 message iterations with field \(r/n\), initial cavity
magnetization .4, and rounding the resulting cavity magnetizations
to millionths. We proposed a dual vector by 160 iterations of the
right side of \eqref{eq:dual} from ones followed by the residual
test in Appendix~\ref{app:sharp}. At 14 vertices we checked all
candidates. On larger graphs we checked the selected sets only, so
the exhaustive numerical ranking there carries no optimality guarantee.

For Table~\ref{tab:matched} and the extension test we used the
original bounds \eqref{eq:box}. We matched graphs by family and
sample index, verifying equality of the integer edge weights.
We determined the side of radius one by rational symmetric elimination
on \eqref{eq:A} for each original graph, every single deletion and
the selected pair. None of these tests gave equality. For each
starting vertex on a regular graph, the winning pair's upper bound
on \(S_D\) was below all twelve competing lower bounds. We used
the upper bound on \(E_D\) of that pair. The comparison with a
retained first vertex is a secondary analysis of the saved intervals.

Our implementation of pseudo-greedy follows Weller and
Domke~\cite[\S6 and supplementary material]{wd}. It deduplicates
the proposals from \texttt{maxW0}, \texttt{maxW}, Mpower,
\texttt{strongCycles}, \texttt{frustCycles}, and their versions
weighted by the singleton entropy from tree-reweighted inference
(TRW). For attractive inputs maximize the sum of conditional Bethe
partition estimates. For mixed signs minimize the corresponding TRW
sum. Propose anew on the residual graph for the second deletion.
We used edge appearance rates from 1000 Kruskal trees with random
edge order, fixed within a selection. TRW used sequential updates
from zero with residual target \(10^{-9}\). The old-message weight
was .25, scheduled to rise to .65 at iteration 1000 and .9 at 3000.
All timed TRW solves stopped within 342 iterations.
For the double loop~\cite{hak} we linearized the negative singleton coefficients,
used five inner sweeps per outer update and stopped below a local-field
change of \(10^{-7}\). The realized-input variant used the double
loop for attractive 14-vertex models and BP for larger attractive
models. Times refer to our implementations.

After selection we used identical conditional synchronous BP from
zero residual messages, damping .5, tolerance \(10^{-9}\) and a limit
of 20000 iterations per assignment. We mixed with the Bethe partition
estimates and compared to double-precision variable elimination at
14 vertices. Observed convergence does not certify global optimality.
The intervals for \eqref{eq:risk} use only the ferromagnetic comparison
and are independent of these realized-input runs.

We timed single-threaded C++17 on arm64 Darwin 27.2.0 with Apple
Clang 21.0.0, \texttt{-O3 -ffp-contract=off}, using a monotone clock.
We rotated method order, took the median of three repetitions per
graph and then the median across graphs. Timing used input 2,
the first realization with random fields and .15 sign-flip probability. Selection includes
proposals and tree generation. It excludes input generation, exact
inference, certificate verification and file operations.

\paragraph{Replication materials.}
The author retains the graph generator, selection and inference
code, saved trials and a check of Table~\ref{tab:matched} in a
separate, unpublished archive. The checks in
Section~\ref{sec:integer} require only the data printed here.

\begingroup
\small
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\endgroup


\begin{thebibliography}{99}
\bibitem{bordenave} C. Bordenave.
A new proof of Friedman's second eigenvalue theorem and its extension
to random lifts. \arxivref{1502.04482v4}, Theorem 1.
\end{thebibliography}
\end{document}